\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=25mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo,microtype,booktabs,xcolor,fancyhdr}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{153D50}
\definecolor{link}{HTML}{075D67}
\hypersetup{linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={The exact hemispherical threshold for cubic Grothendieck kernels},
 pdfauthor={Erika Bene and Tamas Vertesi},
 pdfsubject={Global hemispherical optimality in all dimensions d >= 3 by a finite, exactly checkable verification}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newcommand{\gam}{\gamma_d}
\newcommand{\AB}{A_{\mathrm B}}
\newcommand{\HB}{H_{\mathrm B}}
\newcommand{\winner}[1]{{\color{ink}\bfseries #1}}
\newcommand{\literaturedate}{16 December 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\scshape\color{black}
The exact hemispherical threshold\\[5pt]
for cubic Grothendieck kernels\par}
\vspace{5mm}
{\large Erika Bene and Tam\'as V\'ertesi\par}
\vspace{1.5mm}
{\small\itshape HUN-REN Institute for Nuclear Research, PO Box 51, H-4001 Debrecen, Hungary\par}
\end{center}
\begin{abstract}
We give exact lower bounds on the real Grothendieck constants
$K_{\mathrm G}(d)$ using rotationally invariant cubic kernels and,
for higher orders, a Gaussian method.
For the kernel $t-ct^3$ on
$S^{d-1}$ with $c\ge0$, we prove that aligned hemispheres maximize
the binary score precisely when $c\le(d+1)(d+3)/(3(d+5))$.
This proves Conjecture~1 of Bene and V\'ertesi (\mbox{\arxiv{2609.35399v1}})
for every $d\ge3$. A gamma mixture reduces the intermediate range
to three Gaussian integral inequalities. The proof combines
analytical estimates with a finite, exactly checkable verification
that is uniform in the dimension. The cubic formula
improves the previously reported bounds we identified for
$5\le d\le45$ and gives $K_{\mathrm G}(5)\ge704/455$. For every finite
$d\ge46$, a finite-order specialization of the Gaussian game of
Heilman, Jones and Malavolta improves both the cubic bound and the
earlier benchmarks.
\end{abstract}
\noindent{\small\textbf{Keywords.} Grothendieck inequality, spherical harmonics, Bell inequalities,
Gaussian integrals.}

\section{Introduction}
\subsection{Grothendieck constants and quantum correlations}
Let $M$ be a nonzero real $m_A\times m_B$ matrix. Its binary value and
its vector value of order $d$ are
\begin{align}
 L(M)&=\max_{a_i,b_j\in\{-1,1\}}\sum_{i,j} M_{ij}a_i b_j,
 \label{def:L}\\
 Q_d(M)&=\max_{A_i,B_j\in S^{d-1}}\sum_{i,j} M_{ij}\langle A_i,B_j\rangle .
 \label{def:Q}
\end{align}
Changing all signs on one side permits an absolute value in either
maximum. The real Grothendieck constant of order $d$ and the unrestricted
real constant are
\begin{equation}
 K_{\mathrm G}(d)=\sup_{m_A,m_B,M\ne0}\frac{Q_d(M)}{L(M)},\qquad
 K_{\mathrm G}=\lim_{d\to\infty}K_{\mathrm G}(d).
 \label{def:KG}
\end{equation}
The limit exists by monotonicity and Grothendieck's inequality
\cite{Grot,Pisier}. This is the real case of the order-$d$ definition
reviewed in \cite{WikiGI}, where the notation is $K_{\mathrm G}^{\mathbb R}(d)$.
Comparing the two optimizations also gives approximation algorithms
for the cut norm \cite{Alon}.

In a bipartite correlation Bell experiment, $i$ and $j$ label measurement
settings and each outcome is binary. Local deterministic strategies give
the products $a_i b_j$, and shared randomness takes their convex hull
\cite{Bell,CHSH,Brunner}. Tsirelson's representation of quantum
correlations identifies the quantum value of a correlation functional
with the unrestricted vector value \cite{Ts80,Ts87}. The order $d$
counts real vector coordinates. For the two-qubit singlet, the projective
spin correlations are $-\langle A_i,B_j\rangle$ for directions on $S^2$.
Adding white noise multiplies them by the visibility. The resulting
Werner states \cite{Werner} have critical visibility $1/K_{\mathrm G}(3)$ for
projective measurements \cite{AGT,Hirsch,Designolle}. The zero local
marginals are recovered by a shared random simultaneous sign flip.

\subsection{The problem of lower bounding \texorpdfstring{$K_{\mathrm G}(d)$}{KG(d)} for every order}
To prove a lower bound from a vector assignment one needs an upper bound
on the best binary score. For a common construction in all orders $d\ge3$,
consider the continuous problem of
Bene and V\'ertesi \cite[Eqs.~(34)--(42)]{BV}. Write $\sigma_d$ for
rotation-invariant probability measure on $S^{d-1}$, and set
\begin{align}
 k_c(t)&=t-ct^3,\qquad M_c(x,y)=k_c(\langle x,y\rangle),\quad c\ge0,\label{def:kernel}\\
 L_c(a,b)&=\iint M_c(x,y)a(x)b(y)\,d\sigma_d(x)\,d\sigma_d(y),\qquad
 L(M_c)=\sup_{a,b}L_c(a,b).
 \label{def:binary}
\end{align}
Here the two signs are arbitrary measurable functions. Define $Q_d(M_c)$
by replacing their product by the scalar product of two measurable
unit-vector assignments. Write $\widehat Q_d(M_c)$ for the score of
$A(x)=x$, $B(y)=y$. Put
\[
 H_e(x)=\operatorname{sgn}\langle e,x\rangle,\qquad
 \mu_d=\int |x_d|\,d\sigma_d(x)
 =\frac{\Gamma(d/2)}{\sqrt\pi\,\Gamma((d+1)/2)} .
\]
The common axis $e$ is a unit vector. The value
$L_{\mathrm{HS}}(d,c)=L_c(H_e,H_e)$ is independent of it.
A degree-three perturbation of the equator improves on this value
above the parameter in \cite[Eq.~(58)]{BV}. At that parameter the
quadratic variation in the perturbation vanishes. Conjecture~1 of
\cite{BV} asks for a global inequality against \emph{every} pair
of measurable signs throughout the interval ending there.
Define $c_{\rm crit}(d)$ as the supremum of $c\ge0$ for which aligned
hemispheres are globally optimal.

\subsection{Results}
\begin{theorem}[Conjecture~1 of \cite{BV}]
\label{thm:main}
For each integer $d\ge 3$, put
\begin{equation}
 c_* = \frac{(d+1)(d+3)}{3(d+5)}.
 \label{kgapp:star}
\end{equation}
For $c\ge0$, aligned hemispheres maximize $L_c$ if and only if
$0\le c\le c_*$. Throughout this interval,
\begin{align}
 L(M_c)&=L_{\mathrm{HS}}(d,c)
 =\mu_d^2\left(1-\frac{(3d+1)c}{(d+1)^2}\right),\label{kgapp:L}\\
 Q_d(M_c)&=\widehat Q_d(M_c)
 =\frac1d\left(1-\frac{3c}{d+2}\right).\label{kgapp:Q}
\end{align}
For $0\le c\le c_*$, every maximizing binary pair coincides almost everywhere with
$(H_e,H_e)$ for some unit vector $e$, where
$H_e(x)=\operatorname{sgn}\langle e,x\rangle$. In particular,
$c_{\mathrm{crit}}(d)=c_*(d)$ and
\begin{equation}
 K_{\mathrm G}(d)\ge K_{\mathrm G}^{\mathrm{cub}}(d)
 =\frac{\pi\Gamma(\frac{d+1}{2})^2}{d\,\Gamma(\frac d2)^2}
  \frac{3(d+1)(3d+7)}{4(d+2)(2d+3)}.
 \label{kgapp:bound}
\end{equation}
\end{theorem}
We use $C_d=K_{\mathrm G}^{\mathrm{cub}}(d)$ for the endpoint expression in
\eqref{kgapp:bound}. It is the value proposed in \cite[Eq.~(65)]{BV}.
The cases $d=3,4$ of the binary assertion, with quantitative stability,
were proved by Marseille Team Maths
\cite[Theorem~1.3 and Sections~2.4, 4 and 5]{KGMarseille2026}.
Our proof treats all $d\ge3$ by analytical estimates and a finite,
exactly checkable verification.

\begin{proof}[Proof of Theorem~\ref{thm:main} from the estimates below]
For fixed responses the deficit from the hemispherical score is affine
in $c$. Section~\ref{sec:reduction} proves optimality at $c=0$ and
expresses the deficit at $c=c_*$ in terms of two nonnegative parameters
$X,Z$. Equality at $X=0$ forces both responses to be the same hemisphere.

Suppose $X>0$. Section~\ref{kgapp:inner} proves strict positivity of
the deficit in dimension three. For $n=d-1\ge3$, the projection bound
in Section~\ref{kgapp:outer} treats large $X$, and the meridian estimate
in Section~\ref{kgapp:inner} treats $X+Z\le7/20$. In
Sections~\ref{sec:profile} and~\ref{sec:transfer} we prove strict
positivity throughout the remaining region, including small $X$ with
large $Z$. Interpolation gives \eqref{kgapp:L} and the equality statement.
The perturbation in Section~\ref{sec:sharp} excludes every $c>c_*$.
Section~\ref{sec:spectral} gives \eqref{kgapp:Q}. Taking the ratio at
$c_*$ and passing to finite matrices in Section~\ref{kgapp:consequences}
proves \eqref{kgapp:bound}.
\end{proof}

\begin{corollary}\label{cor:strict}
For every finite $d\ge3$, $K_{\mathrm G}(d)>C_d$. Moreover,
$\lim_{d\to\infty} C_d=9\pi/16$.
\end{corollary}
The strict inequality follows from uniqueness of the maximizing pair
up to a common rotation. We give the argument in
Section~\ref{sec:beyond}. It yields no explicit increment. In particular,
the exact threshold for hemispheres does not optimize the cubic ratio.

\subsection{Proof ideas}
The kernel sees only first and third moments. Decomposing two responses
into their average and half-difference separates the loss in their common
direction from the possible gain due to the negative cubic component.
We align a pole with the first moment of the average. Two weighted deficits
from the northern hemisphere then measure where this loss occurs.

When the first moment is small, we evaluate each response on a
randomly rotated regular decagon. An inequality on five successive
vertices bounds the mass of its projections onto spherical harmonics
of degrees one and three. Near a hemisphere we instead pair opposite
meridians. The resulting estimate matches the leading term of the
loss at the equator, where the second variation vanishes.

In the intermediate range, the even and odd parts of the
half-difference on opposite meridians share a pointwise constraint.
A Gram matrix bounds the contribution of the even part. For the odd
part we write the meridian weight as a mixture of rescaled Gaussians.
This leaves just two scalar moments and removes the dimension from
the integral inequality. We prove three versions of this inequality
by completing squares and bounding integrals of positive parts of
cubics. The three tables in Appendix~\ref{app:rect} give 64 rectangle
comparisons in total, with rational bounds for the integrals.
Positivity of polynomial coefficients in Section~\ref{sec:transfer}
then covers the full range of $1/(d-1)$ without sampling dimensions.

The moment decomposition and the comparison of opposite meridians
build on \cite{KGMarseille2026}. Our one-meridian estimate extends
the differentiation argument for Eq.~(5.2) there to all $n=d-1\ge2$.
The rotation test and the use of one-dimensional profiles are inspired
by \cite{KGHJM2026}. We derive the estimates for the cubic kernel
here. The numerical bound of \cite{KGHJM2026} enters only the separate
comparison in Section~\ref{sec:comparison}.

\subsection{Related work and comparison of lower bounds}\label{sec:related}
The CHSH matrix gives $\sqrt2$ at order two \cite{CHSH,Ts80}.
Krivine proved the matching upper bound \cite{Krivine}.
At order five, Fishburn and Reeds \cite{FR} obtained $10/7$.
Subsequent work on Werner states and dimension witnesses
\cite{Vertesi,DBV,Designolle,DVP} improved the bounds at small orders.
The historical tables in \cite{WikiGI} trace these developments
by dimension. For a finite matrix, the classical
optimization is often the limiting step. Parallel and branch-and-bound
algorithms have extended the sizes accessible to exact computation
\cite{GPU,MBDV}. Rigorous bounds on the optimum are also sufficient
for proving a ratio.

\begin{table}[p]
\centering\small
\caption{Lower bounds for the real Grothendieck constants as of
\literaturedate. We compare the earlier benchmark $D_d$ from
Section~\ref{sec:related}, the Gaussian bound $\HB(d)$ and the cubic
bound $C_d$. Bold indicates the largest value in each row.
The last column gives $\Delta_d=C_d-\max\{D_d,\HB(d)\}$.
We round down to nine decimal places after taking differences.}
\label{tab:bounds}
\smallskip
\fontsize{9.5}{10.27}\selectfont
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
$d$ & Earlier $D_d$ & Gaussian $\HB(d)$ & Cubic $C_d$ & $\Delta_d$ \\
\midrule
2 & \winner{1.414213562} & 1.272863305 & --- & --- \\
3 & \winner{1.444343864} & 1.401616259 & 1.422222222 & $-0.022121642$ \\
4 & \winner{1.505527076} & 1.477101470 & 1.498315298 & $-0.007211778$ \\
\midrule
5 & 1.505527076 & 1.526899489 & \winner{1.547252747} & $+0.020353257$ \\
6 & 1.522787331 & 1.562282208 & \winner{1.581281222} & $+0.018999014$ \\
7 & 1.543721811 & 1.588742965 & \winner{1.606274509} & $+0.017531543$ \\
8 & 1.559666800 & 1.609288949 & \winner{1.625390646} & $+0.016101696$ \\
9 & 1.572212046 & 1.625708498 & \winner{1.640474718} & $+0.014766219$ \\
10 & 1.582338051 & 1.639133323 & \winner{1.652675210} & $+0.013541887$ \\
\addlinespace[1.9pt]
11 & 1.590681945 & 1.650315189 & \winner{1.662743605} & $+0.012428416$ \\
12 & 1.597675494 & 1.659773304 & \winner{1.671191884} & $+0.011418579$ \\
13 & 1.603621574 & 1.667877929 & \winner{1.678380692} & $+0.010502763$ \\
14 & 1.608738878 & 1.674900277 & \winner{1.684571292} & $+0.009671015$ \\
15 & 1.613189234 & 1.681043593 & \winner{1.689957526} & $+0.008913933$ \\
\addlinespace[1.9pt]
16 & 1.617094951 & 1.686463206 & \winner{1.694686204} & $+0.008222997$ \\
17 & 1.620550171 & 1.691279874 & \winner{1.698870531} & $+0.007590656$ \\
18 & 1.623628537 & 1.695588899 & \winner{1.702599184} & $+0.007010284$ \\
19 & 1.626388481 & 1.699466501 & \winner{1.705942604} & $+0.006476103$ \\
20 & 1.628876953 & 1.702974367 & \winner{1.708957450} & $+0.005983082$ \\
\addlinespace[1.9pt]
21 & 1.631132110 & 1.706162961 & \winner{1.711689805} & $+0.005526843$ \\
22 & 1.633185281 & 1.709073962 & \winner{1.714177531} & $+0.005103569$ \\
23 & 1.635062429 & 1.711742097 & \winner{1.716452024} & $+0.004709926$ \\
24 & 1.636785252 & 1.714196535 & \winner{1.718539533} & $+0.004342997$ \\
25 & 1.638372023 & 1.716461953 & \winner{1.720462176} & $+0.004000222$ \\
\addlinespace[1.9pt]
26 & 1.639838241 & 1.718559371 & \winner{1.722238716} & $+0.003679344$ \\
27 & 1.641197138 & 1.720506803 & \winner{1.723885178} & $+0.003378374$ \\
28 & 1.642460077 & 1.722319777 & \winner{1.725415327} & $+0.003095550$ \\
29 & 1.643636874 & 1.724011750 & \winner{1.726841057} & $+0.002829306$ \\
30 & 1.644736049 & 1.725594442 & \winner{1.728172690} & $+0.002578248$ \\
\addlinespace[1.9pt]
31 & 1.645765036 & 1.727078106 & \winner{1.729419238} & $+0.002341132$ \\
32 & 1.646730347 & 1.728471751 & \winner{1.730588594} & $+0.002116842$ \\
33 & 1.647637714 & 1.729783328 & \winner{1.731687707} & $+0.001904379$ \\
34 & 1.648492203 & 1.731019875 & \winner{1.732722717} & $+0.001702842$ \\
35 & 1.649298303 & 1.732187652 & \winner{1.733699069} & $+0.001511417$ \\
\addlinespace[1.9pt]
36 & 1.650060011 & 1.733292238 & \winner{1.734621607} & $+0.001329369$ \\
37 & 1.650780895 & 1.734338626 & \winner{1.735494659} & $+0.001156033$ \\
38 & 1.651464152 & 1.735331297 & \winner{1.736322100} & $+0.000990803$ \\
39 & 1.652112651 & 1.736274282 & \winner{1.737107410} & $+0.000833127$ \\
40 & 1.652728979 & 1.737171221 & \winner{1.737853725} & $+0.000682504$ \\
\addlinespace[1.9pt]
41 & 1.653315471 & 1.738025404 & \winner{1.738563879} & $+0.000538474$ \\
42 & 1.653874243 & 1.738839818 & \winner{1.739240434} & $+0.000400616$ \\
43 & 1.654407214 & 1.739617175 & \winner{1.739885720} & $+0.000268545$ \\
44 & 1.654916131 & 1.740359949 & \winner{1.740501854} & $+0.000141905$ \\
45 & 1.655402586 & 1.741070397 & \winner{1.741090767} & $+0.000020370$ \\
\midrule
46 & 1.655868034 & \winner{1.741750583} & 1.741654223 & $-0.000096360$ \\
47 & 1.656313806 & \winner{1.742402400} & 1.742193837 & $-0.000208564$ \\
48 & 1.656741125 & \winner{1.743027588} & 1.742711090 & $-0.000316498$ \\
49 & 1.657151112 & \winner{1.743627743} & 1.743207343 & $-0.000420401$ \\
50 & 1.657544802 & \winner{1.744204342} & 1.743683850 & $-0.000520493$ \\
\midrule
64 & 1.661770910 & \winner{1.750412427} & 1.748797624 & $-0.001614804$ \\
100 & 1.667221198 & \winner{1.758469023} & 1.755388479 & $-0.003080544$ \\
256 & 1.673146768 & \winner{1.767292614} & 1.762547386 & $-0.004745228$ \\
1000 & 1.675980488 & \winner{1.771536010} & 1.765967992 & $-0.005568018$ \\
\midrule
$\infty$ & \winner{1.773001381} & \winner{1.773001381} & 1.767145867 & $-0.005855515$ \\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\footnotesize
At $d=\infty$ both bold entries use the same reported payoff bound \cite[Appendix~B]{KGHJM2026}.
\end{minipage}
\end{table}

At order three, recent spherical constructions include
\cite{KGMarseille2026,Singh,Pokutta}. The lower bound in
\cite{Pokutta} is $K_{\mathrm G}(3)>1.44434386422$, with a separate explicit
matrix of order $810\,000$ giving a ratio above $1.44433356346$.
At order four, Marseille Team Maths \cite[Theorem~1.1]{KGMarseille2026}
obtain $K_{\mathrm G}(4)\ge9624375\pi^2/63093368>1.5055270762$.
The latter bound carries over to order five by monotonicity. It
exceeds the ratio $1.49936483533988$ in \cite{Pokutta} obtained using
the classical value reported in \cite{MBDV}.

For the unrestricted problem the construction of Davie and Reeds
\cite{Davie,Reeds} remained a benchmark for decades. Its finite-order
form is given in \cite[Section~II.A]{BV}. Recent work of Heilman
\cite{Heilman}, Jones and Malavolta \cite{JM}, Saha et al.\ \cite{Saha}
and Heilman, Jones and Malavolta \cite{KGHJM2026} developed stronger
bounds through Gaussian analysis. These developments complement the
rounding methods used for upper bounds \cite{Krivine,BMMN,HeilmanUpper}.
In Section~\ref{sec:comparison} we apply the normalized
Gaussian vector map of \cite{BOV} to the degree-21 game of
\cite{KGHJM2026}. This gives an explicit lower bound $\HB(d)$ at
each finite order.

Table~\ref{tab:bounds} compares the two bounds derived here with
the strongest earlier benchmarks $D_d$ we identified as of
\literaturedate. For $d=2,3$ we take $D_2=\sqrt2$ and
$D_3=1.44434386422$ from \cite{Krivine,Pokutta}, respectively. For $d=4,5$ we use \cite{KGMarseille2026}. For finite
$d\ge6$ we evaluate the optimized Davie--Reeds construction in
Section~\ref{sec:DR}. For $d=\infty$ we use the reciprocal of the
upper bound on the binary score reported in
\cite[Appendix~B]{KGHJM2026}. This gives $1.773001381$ when rounded
down to nine decimal places. We include limits of finite matrices
and require a rigorous upper bound on the binary optimum in every case.

At each finite order $d\ge5$, both $C_d$ and $\HB(d)$ exceed $D_d$.
The larger of the two is $C_d$ through order 45 and $\HB(d)$ from
order 46 onwards. Sections~\ref{sec:cross} and~\ref{sec:DR} prove these
comparisons for all such orders. In the last row, $D_\infty=\HB(\infty)=\AB$ because
both entries use the same reported payoff bound. The negative value of
$\Delta_\infty$ measures the shortfall of the cubic bound.

\subsection{Organisation}
In Section~\ref{sec:reduction} we reduce the binary problem to the
critical parameter and prove sharpness above it.
Section~\ref{kgapp:outer} treats small first moments. The meridian
moments introduced in Section~\ref{kgapp:moments} yield the local
estimate of Section~\ref{kgapp:inner}. In Section~\ref{sec:profile}
we prove three Gaussian inequalities, with the elementary comparisons
collected in Appendix~\ref{app:rect}. Section~\ref{sec:transfer}
transfers them to the sphere and completes the proof of optimality.
In Section~\ref{kgapp:consequences} we pass to finite matrices and
prove Corollary~\ref{cor:strict}. Section~\ref{sec:comparison} derives
the Gaussian bound in Table~\ref{tab:bounds} and locates the crossover.
We discuss the resulting improvements in Section~\ref{sec:discussion}.

\section{Reduction to the critical parameter}\label{sec:reduction}
\subsection{Scores of aligned hemispheres}
Throughout the proof, terminating decimals in inequalities denote exact
rational numbers. We allow measurable responses with values in $[-1,1]$. Optimizing
each response in turn by taking the sign of its field shows that
the supremum is unchanged. For $j=1,3$ we denote the moment tensor of a response $f$ by
\[
 M_j(f)=\int x^{\otimes j} f(x)\,d\sigma_d(x).
\]
The argument $f$ distinguishes this notation from the kernel $M_c(x,y)$.
Contraction of tensors gives
\begin{equation}
 L_c(f,f)=|M_1(f)|^2-c\|M_3(f)\|_F^2.
 \label{kgapp:contraction}
\end{equation}
More generally,
$L_c(a,b)=M_1(a)\cdot M_1(b)-c\langle M_3(a),M_3(b)\rangle_F$.
For $e$ along the last axis the density of $|x_d|$ at $0<u<1$ is
$(d-1)\mu_d(1-u^2)^{(d-3)/2}$.
Integration gives $M_1(H_e)=\mu_de$ and
\[
 [M_3(H_e)]_{ddd}=\frac{2\mu_d}{d+1},\qquad
 [M_3(H_e)]_{iid}=\frac{\mu_d}{d+1}\quad (i<d).
\]
The remaining entries follow by permutation or vanish by reflection.
Hence $\|M_3(H_e)\|_F^2=(3d+1)\mu_d^2/(d+1)^2$, as claimed
in \eqref{kgapp:L} for the hemispherical pair.
For each unit vector $e$, $e\cdot M_1(f)\le\mu_d$, with equality
only for $f=H_e$ almost everywhere. This proves the binary assertion
at $c=0$ by Cauchy--Schwarz. For each fixed pair the deficit
$L_{\mathrm{HS}}(d,c)-L_c(a,b)$ is affine in $c$. Thus it suffices to
prove nonnegativity and characterize equality at $c=c_*$.

\subsection{Harmonic projections and the vector optimum}\label{sec:spectral}
Let $\Pi_j$ denote orthogonal projection onto the spherical harmonics
of degree $j$ on $S^{N-1}$ with probability measure. The operators
with kernels $t,t^2,t^3$, respectively, are
\begin{align}
 T_1&=\frac{\Pi_1}{N},\quad
 T_2=\frac{\Pi_0}{N}+\frac{2\Pi_2}{N(N+2)},\notag\\
 T_3&=\frac{3\Pi_1}{N(N+2)}
      +\frac{6\Pi_3}{N(N+2)(N+4)}.
 \label{kgapp:proj}
\end{align}
Indeed, their ranges lie in the restrictions of homogeneous
polynomials of the corresponding degrees. Contracting the spherical
moments with traceless symmetric tensors gives the displayed
coefficients. In fact, for a uniform $x\in S^{N-1}$,
\[
 \mathbb E[x_{i_1}\cdots x_{i_{2k}}]=
 \frac{\sum_{\mathcal P}\prod_{\{r,s\}\in\mathcal P}\delta_{i_r i_s}}
 {N(N+2)\cdots(N+2k-2)} ,
\]
where the sum is over pairings. This follows by separating the radius
and direction of a standard Gaussian \cite{Folland,DaiXu}.
For a traceless tensor of rank $j$ the pairings internal to its $j$
indices vanish. At $j=3$ the six remaining pairings give the
coefficient of $\Pi_3$ in $T_3$. Testing $T_3$ on a linear function
gives the three pairings in its $\Pi_1$ term.

For $N=d$, the operator with kernel $k_c$ is
$\alpha_c\Pi_1-\beta_c\Pi_3$, where
\begin{equation}
 \alpha_c=\frac{1-3c/(d+2)}{d},\qquad
 \beta_c=\frac{6c}{d(d+2)(d+4)}.
 \label{kgapp:eigs}
\end{equation}
For $0\le c\le c_*$, $\alpha_c>\beta_c\ge0$, as is seen by checking
the endpoints. Hence the operator norm on vector-valued $L^2$ is
$\alpha_c$. Each unit-vector assignment has $L^2$ norm one, and
$A(x)=B(x)=x$ attains $\alpha_c$. This proves Eq.~\eqref{kgapp:Q}.

\subsection{Sharpness above the threshold}\label{sec:sharp}
Put $n=d-1$ and $\mu=\mu_d$.
We include the cubic deformation from \cite{BV} to make the direction
$c>c_*$ explicit. Write $x=(\sqrt{1-u^2}\,w,u)$ with $-1\le u\le1$.
Let $h(w)=w_1^3-3w_1w_2^2$ and $a_\pm(x)=\operatorname{sgn}(u\pm s h(w))$
for $0<s<1$. Write $H=\operatorname{sgn}u$ and set $a_\pm=H$ at the poles. Here $|h|\le1$,
$\|h\|_2^2=24/[n(n+2)(n+4)]$ and $h$ is a harmonic of degree three.
Let $\rho(u)=(n\mu/2)(1-u^2)^{(n-2)/2}$. At fixed $w$ the exact identity
\[
 \int_{-1}^1(a_\pm-H)\phi(u)\rho(u)\,du
 =\pm2s h(w)\int_0^1\phi(\mp s h(w)t)\rho(\mp s h(w)t)\,dt
\]
holds for every continuous $\phi$. The field of $H$ is
$\phi(u)=\mu u(1-3c/(n+2)+cu^2/(n+2))$, by its third moments.
Expand $L_c(a_+,a_-)-L_c(H,H)$ and divide by $s^2$. The terms
linear in $a_\pm-H$ tend in sum to
$-2\rho(0)\mu(1-3c/(n+2))\|h\|_2^2$. Applying the identity twice
shows that the mixed term tends to $-4\rho(0)^2$ times the equatorial
score $-6c\|h\|_2^2/[n(n+2)(n+4)]$ by \eqref{kgapp:proj}.
Bounded convergence applies in both steps, using the continuous
extension of $\phi(u)/u$. Combining gives
\[
 \lim_{s\downarrow0}\frac{L_c(a_+,a_-)-L_c(H,H)}{s^2}
 =\frac{24\mu^2}{(d+1)(d+3)}\left(\frac c{c_*}-1\right).
\]
In particular, for every $c>c_*$ a sufficiently small strip improves
the hemisphere score. This direction holds for every $d\ge3$.

\subsection{Two scalar deficits}
\label{kgapp:coordinates}

Henceforth write $L_*=L_{\mathrm{HS}}(d,c_*)$,
$\mu=\mu_d$, $\alpha=\alpha_{c_*}$, and $\beta=\beta_{c_*}$.
The kernel is odd in each argument, so taking the odd parts of $a,b$
preserves the score. Continue to denote these parts by $a,b$ and put
$p=(a+b)/2$, $v=(a-b)/2$. Then
\begin{align}
 |p|+|v|&\le1,\notag\\
 L_{c_*}(a,b)&=L_{c_*}(p,p)-L_{c_*}(v,v).
 \label{kgapp:split}
\end{align}
Take the last axis along $M_1(p)$, choosing it arbitrarily if this
vector vanishes. We write
\[
 n=d-1,\quad \eta=1/n,\quad x=(rw,u),\quad r=\sqrt{1-u^2}.
\]
Here $w\in S^{n-1}$ has law $\nu=\sigma_n$. For antipodally even
integrands, the full average equals the northern average $\mathbb E$
with measure
\[
 d\nu(w)\,d\kappa(u),\qquad
 d\kappa(u)=n\mu r^{n-2}\,du,\quad 0\le u\le1 .
\]
This applies to the first and third moments of odd responses. Set
$U=1-p$ on the northern hemisphere and define
\begin{equation}
 X=\frac{\mathbb E[uU]}{\mu},\qquad
 Z=\frac{n\mathbb E[u^3 U]}{\mu}.
 \label{kgapp:xz}
\end{equation}
We have $|v|\le U$, $0\le\eta Z\le X\le1$, and
\begin{align}
 M&=|M_1(p)|=\mu(1-X),\notag\\
 R&=\mathbb E[u^3p]=\mu\left(\frac2{n+2}-\eta Z\right).
 \label{kgapp:mr}
\end{align}
We shall prove that the scaled deficit
\begin{equation}
 \mathcal G=\frac{n+6}{2\mu^2}[L_*-L_{c_*}(a,b)]
 \label{kgapp:gap}
\end{equation}
is strictly positive for $X>0$. If $X=0$, then $p=1$ and $v=0$
almost everywhere in the north. Thus both odd parts are the same
hemisphere sign. Since the original responses lie in $[-1,1]$,
they too equal that sign almost everywhere.

\section{A projection bound away from hemispheres}
\label{kgapp:outer}
\subsection{Five correlated samples}
Extend $s_0,\ldots,s_4\in[-1,1]$ by $s_{i+5}=-s_i$. Then
\begin{equation}
 \sum_{i=0}^4(s_i s_{i+1}-s_i s_{i+2})\le2.
 \label{kgapp:cycle}
\end{equation}
The expression is affine in each variable separately, so we may take
signs. The five cyclic products $b_i=s_i s_{i+1}$ have product $-1$.
The sum equals $\sum_i b_i-\sum_i b_i b_{i+1}$. With one or five
negative $b_i$ it equals $2$ or $-10$, respectively. With three
negative $b_i$ there are at most four sign changes, giving at most
$-1+3=2$.

\subsection{The angular projection in an arbitrary dimension}
\begin{proposition}\label{prop:angular}
On $S^{N-1}$, $N\ge3$, let $\pi_j$ project onto the harmonics of degree $j$ and write $\mathcal P_N=\pi_1+\pi_3$. For every odd $f$ with
$|f|\le1$,
\begin{equation}\label{eq:angular}
 \|\mathcal P_N f\|_2^2\le\gamma_N^\circ:=\frac45+\frac4{5(N+3)}.
\end{equation}
\end{proposition}
\begin{proof}
Apply the inequality \eqref{kgapp:cycle} to successive vertices of a
uniformly rotated regular decagon. Oddness gives the required sign
reversal after five steps. The adjacent and next-to-adjacent inner
products are $a=\cos(\pi/5)$ and $b=\cos(2\pi/5)$. If $S_t$ averages at inner product
$t$, the resulting inequality is
$\langle f,2(S_a-S_b)f\rangle\le4/5$, where
$a=(1+\sqrt5)/4$ and $b=(\sqrt5-1)/4$. The eigenvalue on degree $j$
is $2\mathbb E\operatorname{Re}(z_a^j-z_b^j)$, with
\[
 z_a=a+i\sqrt{1-a^2}\,u,\qquad z_b=b+i\sqrt{1-b^2}\,u,
\]
where $u$ is the first coordinate of a uniform point on $S^{N-2}$.
Here $S_t$ is a contraction on $L^2$ by Jensen's inequality and
rotation invariance. To see that it acts by a scalar on each harmonic
space, first average over thin bands about the latitude at inner
product $t$. Apply the Funk--Hecke formula \cite{DaiXu} and pass to
the limit on continuous harmonics. Evaluating at $e_1$ on
$(x_1+i x_2)^j$ gives the stated eigenvalue.

Put $x=u^2$. For $j=1,3$ the eigenvalue is $1$. For every higher odd $j$
we claim $\operatorname{Re}(z_a^j-z_b^j)\ge-2x$. For $j=5,7$ the left side
plus $2x$ equals, respectively,
\[
 \frac{(1-x)(25x+11)}{32},\qquad
 \frac{175x^3+175x^2-59x+29}{128},
\]
both nonnegative on $[0,1]$. For $j\ge9$ and $x\ge1/10$ the convex function
$|z_a|^j+|z_b|^j$ is at most $2x$, by checking $x=1/10,1$.
For $x\le1/10$ we have $|z_a|\le5/6$, $|z_b|\le9/20$ and
$(\arg z_a)^2\le .54x$. If $j^2x\le1$, then
$\cos(j\arg z_a)\ge .73>(|z_b|/|z_a|)^j$. Otherwise use
$\cos z\ge-z^2/6$, which follows for $z^2\le6$ by the degree-six
Taylor lower bound since $1-z^2/3+z^4/24-z^6/720\ge1-z^2/3+z^4/30>0$, and is immediate outside this interval. This gives
\[
 \operatorname{Re}(z_b^j-z_a^j)
 \le xj^2\left[(9/20)^j+.09(5/6)^j\right]<2x.
\]
In the last inequality the first term including $j^2$ is largest at $9$,
the second at $11$, by consecutive odd-term ratios. The sum of those two maxima is less than $1.53$.
As $\mathbb E x=1/(N-1)$, all the other odd eigenvalues are at least
$-4/(N-1)$. Putting $q=\|\mathcal P_N f\|_2^2$, Parseval now gives
$q-4(1-q)/(N-1)\le4/5$, which is \eqref{eq:angular}.
\end{proof}

\subsection{Application to the two responses}
Use the angular bound in dimension $d$ for both $a$ and $b$.
By the parallelogram identity,
$\|\Pi_1p\|_2^2+\|\Pi_3v\|_2^2\le\gamma_d^\circ$.
As $\|\Pi_1p\|_2^2=d\mu^2(1-X)^2$, dropping the other two
nonpositive terms in the score yields
\[
 \frac{L_{c_*}(a,b)}{\beta d\mu^2}
 \le \frac{\gamma_d^\circ}{d\mu^2}+
 (R_d-1)(1-X)^2,\qquad
 R_d=\frac\alpha\beta=\frac{(3d+7)(d+4)}{2(d+1)(d+3)} .
\]
For a standard Gaussian $G$ in dimension $d$, independence of radius
and direction gives $\mu\mathbb E|G|=\sqrt{2/\pi}$.
Thus $1/(d\mu^2)\le\pi/2<11/7$. We have proved
$\mathcal G>0$ whenever
\begin{equation}\label{outerrange}
 \begin{cases}
 X\ge .43,& 3\le n\le8,\\
 X\ge .611-1/n,& n\ge9 .
 \end{cases}
\end{equation}
For an explicit check, set $H_d=L_* /(\beta d\mu^2)$
and let $x$ be the lower endpoint in \eqref{outerrange}.
The expression
$H_d-11\gamma_d^\circ/7-(R_d-1)(1-x)^2$ is positive.
For the first line put $d=(4+9y)/(1+y)$, $y\ge0$.
The difference is
\[
 \frac{2853222+11043133y+12419120y^2+3323484y^3}
 {2100000(2y+1)^2(12y+7)}.
\]
At $d=9$ its limit is $92319/2800000>0$.
For the second, multiply by $42000000(d-1)^2(d+1)^2(d+3)$ to obtain
\[
 22259d^5+48684590d^4+41104590d^3
 -883010288d^2-923126849d+288325698,
\]
which is positive by pairing the fourth and second powers,
and the third and first powers, for $d\ge10$.

\section{Four moments on each meridian}
\label{kgapp:moments}

The angular test loses precision as $X$ approaches zero.
To keep the loss near the equator, we now exploit the pointwise constraint $|v|\le U$. Introduce
\begin{equation}
 t=\frac{\sqrt n\,u}{r},\qquad
 g_\eta(t)=(1+\eta t^2)^{-1/(2\eta)-2}.
 \label{kgapp:weight}
\end{equation}
Thus $r=(1+\eta t^2)^{-1/2}$,
$du=r^3dt/\sqrt n$, and $r^3d\kappa=\mu\sqrt n\,g_\eta(t)\,dt$.
For $w\in S^{n-1}$, write
\[
 v_\pm(t,w)=v(\pm rw,u),\qquad
 \mathcal A(t,w)=\tfrac12\bigl(|v_+(t,w)|+|v_-(t,w)|\bigr).
\]
For $0\le j\le3$ put
\begin{equation}
 W_j(w)=\int_0^\infty t^j g_\eta(t)
 \frac{v_+(t,w)+(-1)^{j+1}v_-(t,w)}2\,dt .
 \label{kgapp:W}
\end{equation}
Write $\mathbb E_w[F]=\langle F\rangle=\int_{S^{n-1}}F(w)\,d\nu(w)$
for the angular average at fixed height. The expectation $\mathbb E$
in \eqref{kgapp:xz} also averages over height. By invariance under
$w\mapsto-w$ we have $\mathbb E_w[\mathcal A(t,w)]=\mathbb E_w[|v(rw,u)|]$.
Using $t g_\eta\,dt=ur^2d\kappa/\mu$,
$t^3g_\eta\,dt=nu^3d\kappa/\mu$ and $|v|\le U$, we obtain
\begin{align}
 \int_0^\infty t g_\eta(t)\,\mathbb E_w[\mathcal A(t,w)]\,dt
 &=\frac{\mathbb E[ur^2|v|]}{\mu}\le X-\eta Z,\notag\\
 \int_0^\infty t^3g_\eta(t)\,\mathbb E_w[\mathcal A(t,w)]\,dt
 &=\frac{n\mathbb E[u^3|v|]}{\mu}\le Z .
 \label{kgapp:budget}
\end{align}
Both bounds concern the average over meridians. Below we suppress
the arguments of $v_\pm$ and $\mathcal A$ when they are clear.

\subsection{Loss of the average response}
Let $T=\mathbb E[ur^2ww^{\mathsf T}U]$, with
$\operatorname{tr} T=\mu(X-\eta Z)$. Denote its traceless part by
$T_0=T-(\operatorname{tr}T)I_n/n$ and set $s=n\|T_0\|_F/\mu$.
Each block of $M_3(p)$ with one vertical index equals
$(M-R)I_n/n-T_0$. Keeping the three such blocks and the all-vertical
entry in Eq.~\eqref{kgapp:contraction} gives
\begin{align*}
 L_{c_*}(p,p)\le M^2-c_*\big[R^2
 +3\eta(M-R)^2+3\|T_0\|_F^2\big].
\end{align*}
Put
\begin{align*}
 A_\eta&=(1+4\eta)/3,\qquad B_\eta=(1+2\eta)(1+4\eta),\\
 C_\eta&=(1+3\eta)B_\eta/6,\qquad
 \mathcal W=-\frac{n+6}{2\mu^2}L_{c_*}(v,v).
\end{align*}
Substituting Eq.~\eqref{kgapp:mr} gives
\begin{align}
 \mathcal G&\ge D_\eta(X,Z)+\tfrac12 B_\eta s^2-\mathcal W,
 \label{kgapp:D}\\
 D_\eta(X,Z)&=2X+4\eta X^2+(A_\eta-B_\eta X)Z+C_\eta Z^2.
 \notag
\end{align}

\subsection{Gain from the difference response}
Denote the projections on $S^{n-1}$ by $\pi_j$. The four blocks of
$M_3(v)/\mu$, ordered by the number of vertical indices, are
\[
 \sqrt n\langle w^{\otimes3} W_0\rangle,\quad
 \langle w^{\otimes2} W_1\rangle,\quad
 \frac{\langle wW_2\rangle}{\sqrt n},\quad
 \eta\langle W_3\rangle .
\]
Their multiplicities are $1,3,3,1$. The horizontal and vertical
components of $M_1(v)/\mu$ are
$\sqrt n\langle w(W_0+\eta W_2)\rangle$ and
$\langle W_1+\eta W_3\rangle$, respectively. For a real symmetric
matrix $V$ of size two write
\[
 V[f,g]=V_{11}\|f\|_2^2+2V_{12}\langle fg\rangle+V_{22}\|g\|_2^2 .
\]
Using Eq.~\eqref{kgapp:proj} with $N=n$ yields
\begin{align}
 \mathcal W={}&\|\pi_3 W_0\|_2^2+
 K_\eta[\pi_1 W_0,\pi_1 W_2]\notag\\
 &+(1+4\eta)\|\pi_2 W_1\|_2^2+
 J_\eta[\pi_0 W_1,\pi_0 W_3],
 \label{kgapp:gain}\\
 K_\eta={}&
 \begin{pmatrix}-1&-b_\eta\\-b_\eta&(1+5\eta+2\eta^2)/2\end{pmatrix},
 \notag\\
 J_\eta={}&
 \begin{pmatrix}4\eta&-b_\eta\\-b_\eta&(1+3\eta-10\eta^2)/6\end{pmatrix},
 \notag
\end{align}
where $b_\eta=1/2+3\eta$. In detail, the cubic term contributes the
diagonal matrices
$\operatorname{diag}((n+4)/2,B_\eta/2)$ and
$\operatorname{diag}(nB_\eta/2,B_\eta/6)$ to the two quadratic
forms. The linear term subtracts
$(n+6)(1,\eta)^{\mathsf T}(1,\eta)/2$ from each.

\section{The neighborhood of a hemisphere}
\label{kgapp:inner}

The essential estimate is
\begin{equation}
 \|W_0\|_2^2+(1+4\eta)\|W_1\|_2^2
 \le 2(X-\eta Z).
 \label{kgapp:sharp}
\end{equation}
The coefficient of $X$ on the right matches that in
Eq.~\eqref{kgapp:D}. A larger coefficient would leave the sign of
the deficit undetermined near the origin.

\subsection{One meridian}
Return to the height variable $u$ and define
\[
 I(f)=\int_0^1 ur^n f(u)\,du,\qquad
 J(f)=\int_0^1 r^{n+1}f(u)\,du .
\]
Let $b=1/(n+2)$ and $a=(n+4)/3$ in this argument. For $0\le f\le1$,
we claim
\begin{equation}
 J(f)\le \psi(I(f)),\qquad \psi(q)=\sqrt{2q-aq^2},\quad 0\le q\le b .
 \label{kgapp:one}
\end{equation}
If $I(f)=0$, then $f=0$ almost everywhere. At fixed $I(f)>0$, the
initial interval of the same $I$-mass maximizes $J(f)$. Indeed, the ratio of the two weights is $r/u$, a decreasing
function. Subtract the interval indicator from $f$ and integrate
against the first weight times the difference between $r/u$ and
its value at the interval endpoint.

For an interval $[0,u]$ write $I=(1-r^{n+2})/(n+2)$ and
$J=\int_0^u(1-z^2)^{(n+1)/2}\,dz$. The derivative of
$2I-aI^2-J^2$ is $2r^{n+1}\chi(u)$, where
$\chi(u)=u(1-aI)/r-J$. We have $\chi(0)=0$ and
\begin{align*}
 r^3\chi'(u)=1-\frac a{n+2}
 -\frac{a(n+1)}{n+2}r^{n+2}+(a-1)r^{n+4}.
\end{align*}
The right-hand side vanishes at $r=1$ and its derivative with respect
to $r$ is $-a(n+1)r^{n+1}(1-r^2)\le0$. Thus $\chi\ge0$, proving
Eq.~\eqref{kgapp:one} by integration and continuity.

\subsection{Two opposite meridians}
At fixed $w$, use $v_\pm$ as functions of $u$ and put
\[
 o=\tfrac12 J(v_+-v_-),\quad e=\tfrac12 I(v_++v_-),\quad
 j=I(\mathcal A).
\]
We show that $o^2+(n+4)e^2\le2j$. Write $f^\pm=\max(\pm f,0)$ and
$q_1=I(v_+^++v_-^+)$, $q_2=I(v_+^-+v_-^-)$. Hence
$q_1+q_2=2j\le2b$ and $q_1-q_2=2e$.
For $z,z'\in[0,1]$ one has
$|z-z'|\le\min(z+z',2-z-z')$. Applying Eq.~\eqref{kgapp:one}
to the absolute differences of the positive and negative parts
and using monotonicity of $\psi$ gives
\[
 2|o|\le \sum_{i=1}^2 \psi(\min(q_i,2b-q_i)).
\]
It suffices to bound the resulting expression for $q_1,q_2\le b$.
Indeed, for $q_1>b$ the replacement $q_1\mapsto2b-q_1$ leaves the
last bound unchanged and increases $(n+4)e^2-2j$ by
\[
 (2q_1-2b)\big[1-(n+4)(b-q_2)/2\big]\ge0 .
\]
The case $q_2>b$ is symmetric.

Suppose $j>0$, the zero case being immediate.
In the cross term of $(\psi(q_1)+\psi(q_2))^2$ use
$\sqrt{(2-aq_1)(2-aq_2)}\le2-aj$ and
$\sqrt{q_1q_2}=\sqrt{j^2-e^2}\le j-e^2/(2j)$. This gives
\[
 o^2+3ae^2\le 2j-aj^2+
 \left(\frac{11a}{4}-\frac1{2j}\right)e^2 .
\]
Set $z=|e|/j$, so $j(1+z)\le b$. With
$A_{\rm m}=(5n+32)/12$ and $B_{\rm m}=(n+2)/2$,
\[
 \left(\frac{11a}{4}-\frac1{2j}\right)z^2
 \le(A_{\rm m}-B_{\rm m}z)z^2\le\frac{4A_{\rm m}^3}{27B_{\rm m}^2}<a .
\]
The last inequality reduces to
$847n^3+5376n^2+4080n-17216>0$ for $n\ge2$.
This proves the claim. Since $W_0=\sqrt n\,o$, $W_1=ne$ and
$nj=\int_0^\infty t g_\eta\mathcal A\,dt$, averaging and applying
Eq.~\eqref{kgapp:budget} prove Eq.~\eqref{kgapp:sharp}.

In fact, for $n\ge3$ we may strengthen the right side of
\eqref{kgapp:sharp} to $2J_0-\varepsilon J_0^2$, where $J_0=X-\eta Z$ and $\varepsilon=29/100$.
To see this retain $\varepsilon n j^2$ on the left of the two-meridian
inequality $o^2+(n+4)e^2\le2j$.
The reflection for $q_1>b$ still works because the bracket in
its comparison becomes
\[
 1-\frac{(n+4)(b-q_2)}2-\frac{\varepsilon n(b+q_2)}2
 =\frac{n(1-\varepsilon)}{2(n+2)}+\frac{n+4-\varepsilon n}{2}q_2\ge0 .
\]
For $q_1,q_2\le b$, the required slack follows from
$(a-4A_{\rm m}^3/(27B_{\rm m}^2))/n\ge\varepsilon$.
After clearing denominators and writing $y=n-3$, this is
$17y^3+25071y^2+158685y+35675\ge0$.
Since $0\le nj\le n/(n+2)<1$ and $\langle nj\rangle\le J_0\le1$,
average the resulting quadratic bound and use concavity and
monotonicity of $2J_0-\varepsilon J_0^2$ on $[0,1]$.

\subsection{Control of the remaining moments}
Let
\[
 \lambda_\eta=\frac{(1+2\eta)(5+22\eta)}8,\qquad
 \tau_\eta=\frac{(1+4\eta)(5+22\eta)}{12}.
\]
Both $\operatorname{diag}(1,\lambda_\eta)-K_\eta$ and
$\operatorname{diag}(1+4\eta,\tau_\eta)-J_\eta$ are positive semidefinite,
as their top left entries are positive and their determinants vanish.
By orthogonality, Eqs.~\eqref{kgapp:gain} and \eqref{kgapp:sharp}
give
\begin{equation}
 \mathcal W\le 2(X-\eta Z)+\lambda_\eta\|\pi_1 W_2\|_2^2+\tau_\eta Z^2,
 \label{kgapp:Wlocal}
\end{equation}
where $|\langle W_3\rangle|\le Z$ by Eq.~\eqref{kgapp:budget}.
For $b_v=\mathbb E[u^2rwv]$ and a unit vector $e$,
Cauchy--Schwarz and $|v|\le U$ give
\begin{align*}
 |e\cdot b_v|^2
 &\le\mathbb E[u^3 U]\,\mathbb E[ur^2(e\cdot w)^2U]\\
 &=\mu\eta Z\, e^{\mathsf T}Te .
\end{align*}
Since $\|ee^{\mathsf T}-I_n/n\|_F=\sqrt{1-\eta}$, we have
$e^{\mathsf T}Te\le\eta\operatorname{tr}T+\sqrt{1-\eta}\|T_0\|_F$.
Using $b_v=\mu\langle w W_2\rangle/\sqrt n$ now yields
\begin{equation}\label{eq:pione}
 \|\pi_1 W_2\|_2^2=\frac{n^2|b_v|^2}{\mu^2}
 \le Z(X-\eta Z+\sqrt{1-\eta}\,s).
\end{equation}
Using this bound in Eq.~\eqref{kgapp:Wlocal} and minimizing the
right-hand side of Eq.~\eqref{kgapp:D} over $s$ gives
\begin{align}
 \mathcal G&\ge4\eta X^2+
 Z\left[\frac{1+10\eta}{3}-(B_\eta+\lambda_\eta)X+E_\eta Z\right],
 \label{kgapp:small}\\
 E_\eta&=C_\eta+\eta \lambda_\eta-\tau_\eta-\frac{(1-\eta)\lambda_\eta^2}{2B_\eta}.
 \notag
\end{align}

For $d=3$ we need only Parseval and \eqref{kgapp:small}.
If $X\ge1/5$, then
\[
 L_{c_*}(a,b)/\beta\le1+(\alpha/\beta-1)d\mu^2(1-X)^2
 \le 1+16/25<105/64=L_*/\beta ,
\]
using $\|\Pi_1p\|_2^2+\|\Pi_3v\|_2^2\le1$.
Otherwise \eqref{kgapp:small} gives
$\mathcal G\ge2X^2+Z(2-10X-Z/6)\ge4X^2/3>0$ for $X>0$ since $Z\le2X$ and $2-10X\ge0$.

For $n\ge3$ the strengthened estimate adds $\varepsilon(X-\eta Z)^2$ to the
right hand side of \eqref{kgapp:small}. Set $a_{\rm loc}=(1+10\eta)/3$.
If $X+Z\le7/20$, replace $a_{\rm loc}Z$ by its lower bound $20a_{\rm loc}(X+Z)Z/7$.
The resulting quadratic form is positive definite since
\[
 4(4\eta+\varepsilon)(E_\eta+\eta^2\varepsilon+20a_{\rm loc}/7)
 - (B_\eta+\lambda_\eta+2\eta\varepsilon-20a_{\rm loc}/7)^2>0 .
\]
Indeed, multiplying the left hand side by $1411200 n^3(n+4)$ gives
\[
 191617y^4+23995131y^3+421704183y^2+2427168769y+4098186372,\qquad
 y=n-3 .
\]

\section{Three Gaussian inequalities for the intermediate range}
\label{sec:profile}
We estimate two moments of a function on the half-line. The three
rows below correspond to the ranges of $X$ in Section~\ref{sec:transfer}.
In Sections~\ref{sec:profile} and~\ref{sec:transfer} and Appendix~\ref{app:rect},
the upright letters $\mathrm A,\mathrm B,\mathrm C$ label the rows.
The parameters $P,H,\theta,D,\zeta,h$ in a fixed row determine
\[
 k=\frac{5}{8+4\theta-2\theta^2},\qquad
 h_0=h-\frac{4(1+D)\zeta^2}{5D},\qquad
 A=\frac1{4(1+D)},\qquad B=\frac1{4k}.
\]
These constants are independent of dimension. The spherical
coefficients $A_\eta,B_\eta,C_\eta$ and the function $D_\eta$ retain
their meanings from Section~\ref{kgapp:moments}.
\begin{equation}\label{tab:parameters}
\begin{array}{c|rrrrrr}
 &P&H&\theta&D&\zeta&h\\\hline
 \mathrm A&1.745&.138&.26&.12&.081&.0528\\
 \mathrm B&1.68&0&.49&.18&.14&.107\\
 \mathrm C&1.45&0&.64&.31&.248&.219
\end{array}
\end{equation}
Let $g(u)=e^{-u^2/2}$ and $\varphi(v)=\min(v,1-v)$ for $0\le v\le1$.
For any measurable $f:[0,\infty)\to[-1,1]$ put
$M_j=\int_0^\infty u^j g(u)f(u)\,du$, $j=0,2$.
These are scalar moments in this section and the next.
\begin{proposition}\label{prop:profiles}
For every such $f$ and each row of \eqref{tab:parameters},
\begin{equation}\label{eq:profileinput}
 (1+D)(|M_0|-\zeta)_+^2+k(M_2-\theta M_0)^2
 \le h_0+\mathcal C(f),
\end{equation}
where $z_+=\max(z,0)$ and
\[
 \mathcal C(f)=\int_0^\infty u g(u)
 \left[(P+Hu^2)|f(u)|-\varphi(|f(u)|)^2\right]du .
\]
\end{proposition}
The subtraction of $\varphi(|f|)^2$ leaves room for the even part of
the meridian response in Section~\ref{sec:transfer}. The constant
$4/5$ in $h_0$ comes from the angular bound \eqref{eq:angular}.

\begin{proof}
Change the sign of $f$ if necessary and set
$x=M_0\ge0$ and $z=M_2-\theta M_0$.
For real $Y,T$ define
\begin{align*}
 F_p(a,b)&=\int_0^\infty
 [|a+bu^2|-pu-Hu^3]_+g(u)\,du,\\
 \mathcal F(Y,T)&=\tfrac12\sum_{\pm}F_{P\pm1/2}(Y-\theta T,T).
\end{align*}
Then
\begin{equation}\label{eq:support}
 \mathcal C(f)\ge Yx+Tz-\mathcal F(Y,T).
\end{equation}
Indeed, maximize the difference pointwise over $|f|\le1$.
After choosing the sign, the expression is convex in $|f|$ on
each of $[0,1/2]$ and $[1/2,1]$. Its maximum is attained at
$0,1/2$ or $1$, giving exactly the average of the two positive parts.

If $x\le \zeta$, take $Y=0$. On the active set in $F_p(-\theta T,T)$
write $L$ for the integral of $|u^2-\theta|g$ and $j$ for the integral
of $ug$. Then
\[
 L^2\le (2\theta^2+2e^{-\theta/2})j.
\]
In fact below $\sqrt \theta$, use $|u^2-\theta|\le \theta$ and
$(\int v)^2\le 2\int uv$ for $0\le v\le1$ by filling an initial
interval of the same mass. Above $\sqrt \theta$ use Cauchy--Schwarz
and $(u^2-\theta)^2/u\le u(u^2-\theta)$, whose upper bound integrates against
$g$ to $2e^{-\theta/2}$. Combine the two estimates by Cauchy--Schwarz.
Consequently
\[
 F_p(-\theta T,T)\le |T|L-pj\le (2\theta^2+2e^{-\theta/2})T^2/(4p).
\]
Averaging and using $e^{-\theta/2}\le1/(1+\theta/2)$ gives
\[
 \mathcal F(0,T)\le
 \frac{P}{P^2-1/4}\left(2\theta^2+\frac{2}{1+\theta/2}\right)\frac{T^2}{4}
 \le BT^2 .
\]
The last comparison follows by substitution in each row of
\eqref{tab:parameters}.
Choose $T=2kz$ in \eqref{eq:support} to obtain $\mathcal C(f)\ge kz^2$.
This proves \eqref{eq:profileinput} since $h_0>0$.

For $x\ge \zeta$ put $y=2(1+D)(x-\zeta)$, $\xi=2kz$.
Since $x\le\sqrt{\pi/2}<1.254$ and
\[
 |z|\le\int_0^\infty|u^2-\theta|g(u)\,du
 \le(1-\theta)\sqrt{\pi/2}+\tfrac43 \theta^{3/2},
\]
we have $0\le y\le2.64$ in all three cases, with $|\xi|\le1.25$ in A
and $|\xi|\le1.2$ in B and C. For the integral bound, write
$|u^2-\theta|=u^2-\theta+2(\theta-u^2)_+$ and use $g\le1$ in the last term. Completing the squares in \eqref{eq:support} gives
\begin{align}
 &(1+D)(x-\zeta)^2+kz^2-\mathcal C(f)\notag\\
 &\qquad\le\mathcal F(Y,T)-AY^2-BT^2-\zeta Y
       +A(y-Y)^2+B(\xi-T)^2.\label{eq:rect}
\end{align}
Every pair $(Y,T)$ gives a valid bound.
The tables in Appendix~\ref{app:rect} cover these three rectangles
by 25, 22 and 17 smaller rectangles, respectively. On each one the
listed pair makes the right side strictly less than $h_0$.
This proves \eqref{eq:profileinput}.
\end{proof}

\section{From the three estimates to all dimensions}\label{sec:transfer}
We now assume $n\ge3$. We apply Proposition~\ref{prop:profiles} to
the odd part of the meridian response and bound the even part separately.
The spherical kernel stays fixed at $c_*$.
\subsection{Passing from Gaussian profiles to spherical meridians}
Let $O=(v_+-v_-)/2$ and $E=(v_++v_-)/2$, with arguments $(t,w)$.
Parity here refers to $w\mapsto-w$ at fixed $t$. Then
$\mathcal A=\max(|O|,|E|)$ and $|O|+|E|\le1$.
Let $\mathcal W_o,\mathcal W_e$ denote the terms in
\eqref{kgapp:gain} containing respectively $(W_0,W_2)$ and $(W_1,W_3)$.
We first show
\begin{equation}
 \mathcal W_e\le
 \int_0^\infty t g_\eta(t)(1+\eta t^2)\,
 \mathbb E_w[E(t,w)^2]\,dt .
 \label{eq:evengram}
\end{equation}
In the space with weight $tg_\eta(t)(1+\eta t^2)$, the two functionals
$E\mapsto (W_1,W_3)$ have representing functions
$1/(1+\eta t^2)$ and $t^2/(1+\eta t^2)$. Integrating their products
by the substitution $z=(1+\eta t^2)^{-1}$ gives the Gram matrix
\[
 G=\frac{1}{(1+4\eta)(1+2\eta)}
 \begin{pmatrix}1+2\eta&2\\2&8\end{pmatrix}.
\]
Thus $(1+4\eta)G_{11}=1$ and
$\det(I-GJ_\eta)=2/[3(1+2\eta)]>0$.
As $\det J_\eta=-(1+2\eta)(1+4\eta)(3+10\eta)/12<0$, the
eigenvalues of $G^{1/2}J_\eta G^{1/2}$ have opposite signs. The
positive determinant of $I-GJ_\eta$ puts the larger one below one.
In particular, with $m=(\langle W_1\rangle,\langle W_3\rangle)^{\mathsf T}$,
Bessel's inequality gives
\[
 m^{\mathsf T}J_\eta m\le m^{\mathsf T}G^{-1}m
 \le\int_0^\infty tg_\eta(t)(1+\eta t^2)\bigl(\mathbb E_w[E(t,w)]\bigr)^2\,dt .
\]
For the degree-two component, Cauchy--Schwarz and $(1+4\eta)G_{11}=1$
give the same integral bound for $(1+4\eta)\|\pi_2W_1\|_2^2$ with
$\|\pi_2 E(t,\cdot)\|_2^2$ in place of the squared mean. Adding the
two estimates proves \eqref{eq:evengram}, since at each $t$,
\[
 \bigl(\mathbb E_w[E(t,w)]\bigr)^2+\|\pi_2E(t,\cdot)\|_2^2
 \le \mathbb E_w[E(t,w)^2]
\]
by orthogonality.

Put $\mathcal P=\mathcal P_n=\pi_1+\pi_3$, and let $\gamma$ be any bound such that
$\|\mathcal P f\|_2^2\le\gamma$ for all odd $f$ with $|f|\le1$ on
$S^{n-1}$. Use any row of \eqref{tab:parameters}.
Define
\[
 \ell=\frac1{1+2\eta},\qquad \widehat{\theta}=\ell \theta,\qquad
 \widehat k=\frac1{\ell(k^{-1}+(1-\ell)\theta^2)},\qquad
 \widehat h=\ell\left(h+\left(\gamma-\frac45\right)
 \frac{(1+D)\zeta^2}{D}\right).
\]
We claim that
\begin{align}
 \|\mathcal P W_0\|_2^2+
 \widehat k\|\mathcal P(W_2-\widehat{\theta} W_0)\|_2^2+\mathcal W_e
 &\le \widehat h+P(X-\eta Z)+(\eta+(1+4\eta)H)Z .
 \label{eq:transferred}
\end{align}

The reason a dimension-free estimate suffices is that the weight
$g_\eta$ is a mixture of rescaled Gaussians.
Let $S$ have the gamma distribution with shape $(n+2)/2$ and
rate $n/2$, and use $f(u)=O(u/\sqrt S,w)$ in
\eqref{eq:profileinput}. With $\mathbb E_S$ denoting expectation in $S$,
\[
 \mathbb E_S S=\ell^{-1},\qquad
 \mathbb E_S(1/S)=1,\qquad
 \ell\mathbb E_S[Sg(\sqrt S t)]=g_\eta(t),\qquad
 \ell\mathbb E_S[S^2g(\sqrt S t)]=
 \frac{1+4\eta}{1+\eta t^2}g_\eta(t).
\]
The identities follow from the Laplace transform
$\mathbb E_S e^{-z S}=(1+2z/n)^{-(n+2)/2}$ and the gamma integral.
The profiles are bounded, so the displayed moments and all integrals
below are absolutely convergent.

For each $S$, write $M_0$ as its truncation to $[-\zeta,\zeta]$ plus the
remainder. Both are odd in $w$, so the squared norm of $\mathcal P M_0$
is bounded by
$(1+D)\langle (|M_0|-\zeta)_+^2\rangle+(1+D)\zeta^2\gamma/D$.
Apply $\ell\mathbb E_S\langle\cdot\rangle$ to
\eqref{eq:profileinput} and project the second square as well.
Substituting $u=\sqrt S t$ gives
\begin{align*}
 &\ell\mathbb E_S\big(\|\mathcal P M_0\|_2^2+
 k\|\mathcal P(M_2-\theta M_0)\|_2^2\big)\\
 &\quad\le\widehat h+
 \int_0^\infty t g_\eta(t)\,
 \mathbb E_w\!\left[\left(P+\frac{(1+4\eta)Ht^2}{1+\eta t^2}\right)|O|
 -\varphi(|O|)^2\right]\,dt .
\end{align*}
To estimate the left side, note that
$W_0=\ell\mathbb E_S[\sqrt S M_0]$ and
$W_2=\ell\mathbb E_S[M_2/\sqrt S]$.
In the Hilbert space of pairs with measure $\ell\,d\mathbb P_S$,
the functions
\[
 (\sqrt S,0),\qquad
 (\theta/\sqrt S-\widehat{\theta}\sqrt S,1/\sqrt{kS})
\]
are orthogonal with squared norms $1$ and $\widehat k^{-1}$.
Apply Bessel's inequality to
$(\mathcal P M_0,\sqrt k\,\mathcal P(M_2-\theta M_0))$ and integrate in $w$.
The resulting lower bound is precisely the sum of the first two
terms on the left of \eqref{eq:transferred}.
Finally,
$E^2-\varphi(|O|)^2\le\mathcal A-|O|$. If $|E|\le |O|$ this follows
from $|E|\le1-|O|$, and otherwise it follows from
$|E|^2-|O|^2\le |E|-|O|$.
Adding \eqref{eq:evengram}, using $P\ge1$, $E^2\le\mathcal A$
and the two budgets \eqref{kgapp:budget} proves \eqref{eq:transferred}.

To return to $\mathcal W$, write
\[
 \delta=\frac{1+5\eta+2\eta^2}{2}-\widehat k+
 \frac{(b_\eta-\widehat k\widehat{\theta})^2}{2+\widehat k\widehat{\theta}^2}.
\]
Completing the square in the first component of $K_\eta$ shows
\[
 K_\eta[x,y]\le \|x\|_2^2+\widehat k\|y-\widehat{\theta} x\|_2^2+
 \delta\|y\|_2^2.
\]
Apply this with $x=\pi_1W_0$ and $y=\pi_1W_2$. Dropping the
nonnegative term $\widehat k\|\pi_3(W_2-\widehat{\theta} W_0)\|_2^2$
from the left of \eqref{eq:transferred}, we see that its right side
plus $\delta\|\pi_1 W_2\|_2^2$ bounds $\mathcal W$ from above.

\subsection{Comparison with the hemispherical loss}
There is a common upper bound for the three values of $\delta$,
\[
 \delta_0=\eta(2.47+5.5\eta).
\]
Indeed $100(\delta_0-\delta)/\eta$ equals, in order A, B, C,
\[
 \frac{8543+138766\eta}{45369+92428\eta},\qquad
 \frac{7(550721+1348402\eta)}{201601+427212\eta},\qquad
 \frac{4(6113+15106\eta)}{841+1842\eta}.
\]
Replace $\delta$ by $\delta_0$, use \eqref{eq:pione} and minimize
the resulting quadratic in $s$ from \eqref{kgapp:D}.
With $\gamma=4/5+4\eta/5$ as allowed by \eqref{eq:angular},
we obtain
\begin{equation}
 \mathcal G\ge a(X)+b(X)Z+\widetilde C_\eta Z^2,\qquad
 \begin{aligned}
 a(X)&=(2-P)X+4\eta X^2-\widehat h,\\
 b(X)&=A_\eta+(P-1)\eta-(1+4\eta)H-\widetilde B_\eta X,\\
 \widetilde B_\eta&=B_\eta+\delta_0,\\
 \widetilde C_\eta&=C_\eta-.6\eta^2+9.9\eta^3.
 \end{aligned}
 \label{eq:finalquad}
\end{equation}
Here $\widetilde C_\eta>0$ is a lower bound for
$C_\eta+\eta\delta_0-(1-\eta)\delta_0^2/(2B_\eta)$.
After multiplication by $20000B_\eta/\eta^2$ the difference is
$391+69709\eta-67600\eta^2-401500\eta^3$,
a concave polynomial positive at $0,1/3$.

Use the three estimates on the following intervals.
\[
\begin{array}{c|c|c}
  &n\ge N& x_-\le X\le x_+\\\hline
 \mathrm A&3& .21\le X\le .35\\
 \mathrm B&3& .35\le X\le .43\\
 \mathrm C&9& .43\le X\le .611-\eta
\end{array}
\]
For each row, $4\widetilde C_\eta a(X)-b(X)^2$ is concave in $X$ and positive
at both endpoints. Hence \eqref{eq:finalquad} is strictly positive
for every $Z$ on these intervals.

There is one more region. Use A when $0\le X\le .21$ and $Z\ge z=.35-X$.
The derivative $b(X)+2\widetilde C_\eta z$ at $z$ is decreasing in $X$ and positive
at $.21$. Thus the minimum is at $z$. Write
\[
 a(X)+b(X)(.35-X)+\widetilde C_\eta(.35-X)^2=U X^2+V X+W .
\]
Here $U>0$ and $4UW-V^2>0$. This gives the required strict inequality.

\paragraph{Arithmetic for the preceding comparisons.}
For clarity, the following are short coefficient checks. For each
polynomial $p(\eta)$ below, of degree $m$, write
$T(y)=(y+N)^m p(1/(y+N))$.
We have $y=n-N\ge0$. The last column gives a strict lower bound
on every coefficient of
$T$ except the leading one, after division by the positive leading
coefficient $p(0)$. For the common concavity test use $N=3$.
\[
\begin{array}{l|c|r|r|r}
 p&\text{row}&m&p(0)&\text{lower bound}\\\hline
 \widetilde B_\eta^{\,2}-16\eta \widetilde C_\eta&\text{all}&4&1&26\\
 (1+2\eta)(4\widetilde C_\eta a(x_-)-b(x_-)^2)&\mathrm A&5&641/2250000&552\\
 (1+2\eta)(4\widetilde C_\eta a(x_+)-b(x_+)^2)&\mathrm A&5&851/2250000&382\\
 (1+2\eta)(4\widetilde C_\eta a(x_-)-b(x_-)^2)&\mathrm B&5&11/3600&147\\
 (1+2\eta)(4\widetilde C_\eta a(x_+)-b(x_+)^2)&\mathrm B&5&199/18000&56\\
 (1+2\eta)(4\widetilde C_\eta a(x_-)-b(x_-)^2)&\mathrm C&5&209/90000&215\\
 (1+2\eta)(4\widetilde C_\eta a(x_+)-b(x_+)^2)&\mathrm C&7&8411/9000000&232\\
 b(.21)+.28\widetilde C_\eta&\mathrm A&3&4/125&2\\
 U&\mathrm A&3&7/6&20\\
 (1+2\eta)(4UW-V^2)&\mathrm A&5&20459/9000000&507
\end{array}
\]
These bounds follow by substitution into \eqref{eq:finalquad}.
For instance, $\widetilde B_\eta=1+8.47\eta+13.5\eta^2$,
$\widetilde C_\eta=1/6+1.5\eta+(56/15)\eta^2+13.9\eta^3$.
The first row gives $T$ with coefficients in ascending order
$1605.7681$, $16661731/15000$, $257.2009$, $3941/150$, $1$.
For any row, if $p=\sum p_i\eta^i$, the coefficient of $y^j$ is
$\sum_{i=0}^{m-j}\binom{m-i}{j}N^{m-i-j}p_i$.
No range of dimensions needs to be sampled.

\paragraph{Conclusion of the global inequality.}
Dimension three was settled in Section~\ref{kgapp:inner}.
For $n\ge3$ the region $X+Z\le .35$ is covered there as well.
The complementary region is covered by the three intervals above,
the extra region for A, and \eqref{outerrange}.
Thus $\mathcal G>0$ whenever $X>0$. For $X=0$ the two signs are
aligned hemispheres. Affine interpolation and the perturbation in
Section~\ref{sec:reduction} prove the threshold and its equality statement.

\section{Consequences for the Grothendieck constants}
\label{kgapp:consequences}

Partition $S^{d-1}$ into finitely many measurable
cells $D_i$ of diameter at most $\delta$ and choose $x_i\in D_i$.
Such partitions follow from a finite cover by balls of radius
$\delta/2$. Define
\begin{equation}
 A_{ij}=\int_{D_i}\int_{D_j}
 k_{c_*}(\langle x,y\rangle)\,d\sigma_d(y)\,d\sigma_d(x).
 \label{kgapp:finite}
\end{equation}
Each sign assignment lifts to a pair of cellwise constant responses,
so $L(A)\le L_*$. The assignment $A_i=B_i=x_i$ scores
within $2\delta\|k_{c_*}\|_\infty$ of $\alpha$, since the scalar
product changes by at most $2\delta$. Taking $\delta\downarrow0$
gives $K_{\mathrm G}(d)\ge\alpha/L_*$. Substitution of
$\mu_d=\Gamma(d/2)/[\sqrt\pi\,\Gamma((d+1)/2)]$ proves
Eq.~\eqref{kgapp:bound}.

With $\binom{2m}{m}=b_m$, the gamma factor
$1/(d\mu_d^2)$ in \eqref{kgapp:bound} equals
$\pi^2 m b_m^2/(2\cdot16^m)$ if $d=2m$, and
$16^m/((2m+1)b_m^2)$ if $d=2m+1$.
Some exact values are
\[
\begin{array}{c|c|c@{\qquad}c|c|c}
 d & c_* & C_d & d & c_* & C_d \\ \hline
 3 & 1 & 64/45 &7 & 20/9 & 2048/1275\\
 4 & 35/27 & 855\pi^2/5632 &8 & 33/13 &205065\pi^2/1245184\\
 5 & 8/5 & 704/455 &9 & 20/7 &278528/169785\\
 6 & 21/11 &2625\pi^2/16384 &10 & 143/45 &8076915\pi^2/48234496
\end{array}
\]
Since $\Gamma((d+1)/2)/\Gamma(d/2)\sim\sqrt{d/2}$, we obtain
\[
 K_{\mathrm G}\ge\lim_{d\to\infty}K_{\mathrm G}^{\rm cub}(d)=\frac{9\pi}{16}.
\]

\subsection{Strict improvement beyond the endpoint}\label{sec:beyond}
In fact, $K_{\mathrm G}(d)>K_{\mathrm G}^{\mathrm{cub}}(d)$ for every fixed finite
$d\ge3$. To see this, write $L(c)=L(M_c)$. In the weak-star compact
product of the two unit balls of $L^\infty$, the coefficients of
$L_c(a,b)$ as an affine function of $c$ are continuous, being finite
sums of products of moments. Their image in $\mathbb R^2$ is thus
compact. Every maximizing pair at $c_*$ is an aligned pair of
hemispheres, so all active affine functions have the same slope
$-\mu^2 b$, where $b=(3d+1)/(d+1)^2$. The right difference
quotient of $L$ is bounded below by this slope and above by the slope
of any maximizer at $c_*+\epsilon$ for $\epsilon>0$. Compactness
forces the latter slopes to tend to $-\mu^2 b$ as $\epsilon\downarrow0$.
Consequently,
\[
 \left.\frac{d}{dc}\frac{\widehat Q_d(M_c)}{L(c)}
 \right|_{c=c_*+}
 =\frac{b-3/(d+2)}{d\mu^2(1-bc_*)^2}>0 .
\]
Indeed $b-3/(d+2)=(d-1)/[(d+1)^2(d+2)]$. A sufficiently small
increase in $c$ therefore raises the ratio.
By continuity $\alpha_c>\beta_c$ persists on a right neighborhood of
$c_*$, so the natural vector assignment is still optimal there.
The same finite-matrix approximation at this new parameter proves
Corollary~\ref{cor:strict}. The argument gives no explicit size for
the gain.
\section{Comparison with other lower bounds}\label{sec:comparison}
\subsection{Finite-order consequences of a Gaussian game}\label{sec:gauss}
Write $\Pi^{\rm G}_j$ for the orthogonal projection onto Hermite degree
$j$ in standard Gaussian space. The game in \cite[Eq.~(4.1)]{KGHJM2026}
is $Q=\sum_{k=0}^{10}q_{2k+1}\Pi^{\rm G}_{2k+1}$ with the following
exact coefficients, displayed as integers after rescaling.
\begin{center}\small
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr}
\toprule
$j$ & $10^{12}q_j$ & $j$ & $10^{12}q_j$ & $j$ & $10^{12}q_j$\\
\midrule
1 & $1000000000000$ & 9 & $86465878916$ & 17 & $-58106583958$\\
3 & $-654509751718$ & 11 & $76371662489$ & 19 & $-41412929910$\\
5 & $-159925966134$ & 13 & $72282834573$ & 21 & $16668224599$\\
7 & $47785078787$ & 15 & $-4420811526$ &&\\
\bottomrule
\end{tabular}
\end{center}
Theorem~4.1 of Heilman, Jones and Malavolta \cite{KGHJM2026}
bounds the binary score by $1000/1773$ in every input dimension.
Table~\ref{tab:bounds} uses a slightly sharper number from their
verification run. By Proposition~B.2 and Eqs.~(B.12) and~(B.15)
of \cite{KGHJM2026}, the largest endpoint bound over the 35 intervals
bounds the binary score. At the end of Appendix~B the authors report
that all 35 rows pass and give the maximum, rounded upward, as
$0.564015352833$. Taking this reported maximum as an external
computer-assisted input gives
\begin{equation}\label{gauss:normalization}
 \AB=\frac{1}{0.564015352833},\qquad
 \sup_{|a|,|b|\le1}\langle a,Qb\rangle\le\frac{1}{\AB}.
\end{equation}
The proof of Theorem~\ref{thm:main} is independent of this
estimate and of the degree-21 game.

Take the input space to be $\mathbb R^d$ with standard Gaussian measure. Use $F(x)=x/\|x\|$ on both sides, defining it arbitrarily on the null set $x=0$. Write
\[
 \gam=\frac2d\left[\frac{\Gamma((d+1)/2)}{\Gamma(d/2)}\right]^2,\qquad
 b_k(d)=\frac{(1/2)_k^2}{k!\,(1+d/2)_k},\qquad
 T(d)=\sum_{k=0}^{10}q_{2k+1}b_k(d),
\]
where $(a)_k$ is the rising factorial. For jointly Gaussian $X,Y$ with standard marginals
and cross-covariance $tI_d$, $|t|<1$, the Hermite expansion and
\cite[Lemma~2.1]{BOV} give
\[
 \sum_{j\ge0} t^j\sum_{i=1}^d\|\Pi^{\rm G}_jF_i\|_2^2
  =\mathbb E[F(X)\cdot F(Y)]
  =\gam\sum_{k\ge0} b_k(d)t^{2k+1}.
\]
Comparing coefficients of $t^{2k+1}$ and summing with weights
$q_{2k+1}$ gives the vector score $\gam T(d)$.
Approximate $F$ uniformly by unit-valued simple functions using a
finite net of its range. Each Hermite projection here has finite rank
and an integrable kernel in dimension $d$. Integrating the game kernel
over the products of the cells gives a finite matrix. Its sign score
is at most $1/\AB$, since its signs lift to measurable responses.
The vector scores converge by integrability. Consequently,
\begin{equation}\label{gauss:formula}
 K_{\mathrm G}(d)\ge \HB(d):=\AB\gam T(d).
\end{equation}
The coefficients $q_j$ determine the dependence on $d$ through $T(d)$.
Since $\gamma_d\to1$, $q_1=1$ and $b_k(d)\to0$ for $k\ge1$,
we recover $\lim_{d\to\infty}\HB(d)=\AB$.

Using only Theorem~4.1 of \cite{KGHJM2026} amounts to replacing
$\AB$ by $1.773$ in \eqref{gauss:formula}. To quantify the difference,
note that the Hermite weights of $F$ are nonnegative and sum to one
by Parseval. The first weight is $\gamma_d$ and $|q_j|\le1$, so
$2\gamma_d-1\le\gamma_d T(d)\le1$. Also
$\gamma_d=(\mathbb E\|X\|)^2/d\ge2/\pi$ by
$\|X\|\ge\sum_i|X_i|/\sqrt d$. Hence for every $d\ge2$,
\[
 0\le \HB(d)-1.773\,\gamma_d T(d)
 \le\AB-1.773=\frac{779427091}{564015352833000}<1.4\cdot10^{-6}.
\]

\subsection{The crossover at orders 45 and 46}\label{sec:cross}
We prove the crossover simultaneously for both normalizations.
Let $\omega\in[1.773,\AB]$ and extend the formulas to
real $d\ge5$. Dividing by $\gam>0$ gives $C_d/\gam=\pi R(d)$, where
\[
 R(d)=\frac12\left(\frac98+\frac3{4(d+2)}-\frac{15}{8(2d+3)}\right).
\]
Since $(d+2)/(2d+3)\le7/13$, we have
\[
 (d+2)^2\pi R'(d)\le \frac{\pi}{2}\left(-\frac34+\frac{15}4\left(\frac7{13}\right)^2\right)<0.53 .
\]
Now $b_1=1/[2(d+2)]$. For $k\ge2$,
$-b_k'=b_k\sum_{j=1}^k(d+2j)^{-1}$, so
$-(d+2)^2b_k'\le k(d+2)b_k(d)\le7k b_k(5)$. Keeping only unfavorable
terms after degree three gives
\[
 (d+2)^2 \omega T'(d)\ge 1.773\left(-\frac{q_3}2-
  7\sum_{k=2}^{10} k\max(q_{2k+1},0)b_k(5)\right)>0.54 .
\]
Thus $\omega T(d)-\pi R(d)$ is strictly increasing on $[5,\infty)$.

\paragraph{The two adjacent orders.}
Substituting the rational coefficients from Section~\ref{sec:gauss}
and bounding $\pi$ by the method in Section~\ref{sec:numbers}, we get
$3.14159265358979<\pi<3.14159265358980$ and
\[
\begin{aligned}
 20.598&<10^6\bigl(\pi R(45)-\AB T(45)\bigr)<20.599,\\
 97.412&<10^6\bigl(\AB T(46)-\pi R(46)\bigr)<97.413,\\
 96.040&<10^6\bigl(1.773\, T(46)-\pi R(46)\bigr)<96.041 .
\end{aligned}
\]
These differences are normalized by $\gamma_d$. Since $T(d)>0$
at both orders by Section~\ref{sec:gauss}, the first and third lines give the signs for every
$\omega$ in the stated interval. Restoring the positive factor $\gamma_d$
proves
\begin{equation}\label{gauss:cross}
 C_d>\HB(d)\quad(5\le d\le45),\qquad
 \HB(d)>C_d\quad(d\ge46).
\end{equation}
The same crossover follows using only Theorem~4.1 of \cite{KGHJM2026}.

For comparison, the degree-three Gaussian game of \cite{Saha},
in the normalization of \cite[footnote~4]{KGHJM2026}, gives
$(6\pi/11)\gam(1-b_1(d)/2)$ by the same calculation. After division by
$\gam$, it is below $\AB T(5)$ at order five. Its derivative is
$6\pi/[44(d+2)^2]$, so the preceding estimate keeps it below the
degree-21 bound for all $d\ge5$.

\subsection{Optimizing the finite-order Davie--Reeds bound}\label{sec:DR}
We justify the optimization used for the earlier benchmark $D_d$
in Table~\ref{tab:bounds}. For $d\ge5$, consider
$d\langle x,y\rangle-\rho\delta_x(y)$ with $0\le\rho<1$, as in
\cite[Eqs.~(20)--(33)]{BV}. Its natural vector assignment scores
$1-\rho$. The cell construction in \eqref{kgapp:finite} applies with
diagonal entries decreased by $\rho\,\sigma_d(D_i)$.
Put $m_d=d\mu_d^2=2/(\pi\gamma_d)$, $z=1/d$, let $Y$ be the
last coordinate of a uniform sphere point, and define for $0\le x\le\sqrt d$
\begin{align*}
 P_d(x)&=\Pr(|Y|\le x/\sqrt d)
 =(1-z)\sqrt{m_d}\int_0^x(1-s^2/d)^{(d-3)/2}\,ds,\\
 G(x)&=m_d(1-x^2/d)^{d-1},\qquad r(x)=x\sqrt{G(x)} .
\end{align*}
The exact binary value is
\begin{equation}\label{dr:binary}
 L_\rho=\max_{0\le x\le\sqrt d}\{G(x)+\rho(2P_d(x)-1)\}.
\end{equation}
Indeed, for signs the functions $p=(a+b)/2$ and $v=(a-b)/2$ have
disjoint supports, the agreement and disagreement sets. Fix the measure
$P_d(x)$ of the latter. The linear part is
$d(|M_1(p)|^2-|M_1(v)|^2)$. Along the direction of $M_1(p)$ the largest
possible first moment is obtained by filling the two caps of largest
absolute height first and choosing the sign of that height. Integration
gives $d|M_1(p)|^2\le G(x)$. Equality is attained with $v=1$ on the
complementary strip and zero elsewhere, since its first moment vanishes.
The diagonal contribution is $\rho(2P_d(x)-1)$.

We claim that the unique solution $x_*$ of $2P_d(x)+G(x)=1$ lies in
$(0,a)$ with $a=13/50$. We have $m_d<1$ by strict Cauchy--Schwarz,
and $G'=-2P_d'r$. Since $r$ increases up to $x=1$ and decreases thereafter,
$r\le r(1)<1$, so $2P_d+G$ increases strictly. To show $2P_d(a)+G(a)>1$,
we use a uniform lower estimate on $m_d$.

Indeed $m_d\ge(2/\pi)(1+z/2)$. To see this, $m_{d+2}/m_d=d(d+2)/(d+1)^2$, so $m_d/(1+1/(2d))$ decreases along each parity to $2/\pi$. Thus $m_d>0.6366(1+z/2)$ and $\sqrt{m_d}>0.7978(1+0.24z)$. The density of $|Y|$ is $(d-1)\mu_d(1-t^2)^{(d-3)/2}$ for $0<t<1$. Integrate the Bernoulli lower bound for this power and apply it also to $G(a)$. Then
\begin{align*}
 2P_d(a)+G(a)\ \ge{}& 2(0.7978)a(1-z)(1+0.24z)
 \left(1-\frac{a^2(1-3z)}6\right)\\
 &+0.6366(1+z/2)\left(1-a^2(1-z)\right)>1 .
\end{align*}
The right side is a concave cubic on $[0,1/5]$, exceeding $1.0037$ at both ends.

For every $0\le\rho<1$, evaluating \eqref{dr:binary} at $x_*$ gives
\[
 L_\rho\ge G(x_*)+\rho(2P_d(x_*)-1)=(1-\rho)G(x_*),
 \qquad
 \frac{1-\rho}{L_\rho}\le\frac1{G(x_*)}.
\]
To show that this upper bound is attained, take
$\rho_* = r(x_*)<a$. The derivative of the objective in
\eqref{dr:binary} is $2P_d'(x)(\rho_*-r(x))$. By the monotonicity of
$r$ on either side of $1$, the maximum can occur only at $x_*$
or at $\sqrt d$. The value at $\sqrt d$ is $\rho_*$, whereas
\[
 (1-\rho_*)G(x_*)\ge (1-a)(2/\pi)(1-a^2)>a>\rho_* .
\]
Thus $L_{\rho_*}=(1-\rho_*)G(x_*)$ and the optimal ratio for the
natural vector assignment is $1/G(x_*)$. This also identifies the
unique optimal parameter. Equality in the upper bound requires $x_*$
to maximize \eqref{dr:binary}. Since $x_*$ is interior and
$P_d'(x_*)>0$, stationarity forces $\rho=r(x_*)$. In particular,
\[
 \frac1{G(x_*)}\le\frac{\pi\gamma_d}{2(1-a^2)}<1.68497\,\gamma_d .
\]
Both $C_d/\gamma_d$ and $\HB(d)/\gamma_d$ exceed $1.68497$ at five
and increase thereafter by the formulas in Section~\ref{sec:cross}.
The order-four bound inherited by monotonicity is below $\HB(5)$.
For completeness, $\gamma_d$ increases with integer $d$. This follows from
$\gamma_d=(\mathbb E\sqrt{(G_1^2+\cdots+G_d^2)/d})^2$
by Jensen's inequality applied to the $d+1$ leave-one-out averages
of $d+1$ independent squared standard normals.

\subsection{Rounding the entries of Table~\ref{tab:bounds}}\label{sec:numbers}
We give details of the precision used for the comparison. All entries
can be enclosed by rational intervals. In Machin's formula
$\pi=16\arctan(1/5)-4\arctan(1/239)$, bound each arctangent by the
24- and 25-term partial sums of its alternating series. For $\gamma_d$
use the recurrence
\[
 \gamma_1=2/\pi,\qquad \gamma_2=\pi/4,\qquad
 \gamma_{d+2}=\frac{(d+1)^2}{d(d+2)}\gamma_d .
\]
In particular, $\gamma_{45}>0.98895$ and $\gamma_{46}>0.98919$.
These factors convert the normalized differences in
Section~\ref{sec:cross} into the gains in Section~\ref{sec:discussion}.
For example, even with the value from Theorem~4.1 of \cite{KGHJM2026},
\[
 10^6\bigl(1.773\,\gamma_{46}T(46)-C_{46}\bigr)
 >0.98919\cdot96.040>95 .
\]
For square roots, compare squares at the interval endpoints to obtain
enclosures with endpoints on the $10^{-36}$ grid.

For each Davie--Reeds entry, bisect $[0,13/50]$ 55 times using the
sign of $2P_d(x)+G(x)-1$. In the binomial series for $G(x)/m_d$ and
$P_d(x)/[(1-z)\sqrt{m_d}\,x]$, successive absolute term ratios are at most
$x^2\le0.0676$ up to termination or indefinitely. Thus 34 terms
leave an absolute error at most $0.0676^{34}/(1-0.0676)<2\cdot10^{-34}$.
With these bounds the sign is determined at every midpoint. Since
$G$ is decreasing, the two endpoints of the final interval enclose
$1/G(x_*)$ upon applying $1/G$. Form the differences $\Delta_d$
before rounding. For each numerical entry both ends of the resulting
interval give the same value when rounded down to nine decimal places.

\clearpage
\section{Discussion}\label{sec:discussion}
The two constructions improve the state of the art for every finite
order $d\ge5$ covered by our comparison. Writing $D_d$ for the
strongest earlier lower bound we identified as of \literaturedate,
we obtain
\[
 K_{\mathrm G}(d)\ \ge\
 \begin{cases}
  C_d, & 5\le d\le45,\\
  \HB(d), & d\ge46
 \end{cases}
 \quad >D_d .
\]
We obtain no improvement at orders two, three or four.

The cubic formula gives the larger gain at 41 consecutive orders,
from $d=5$ through $d=45$.
At $d=5$ we have $\mu_5=3/8$ and $c_*=8/5$. The exact scores
$L_*=13/320$ and $\widehat Q_5(M_{8/5})=11/175$ give
$C_5=704/455$, improving on the order-four bound inherited by
monotonicity by more than $0.04172$. Even compared with the
Gaussian value $\HB(5)$, the gain exceeds $0.02035$.
At order seven the same argument gives the exact endpoint ratio
$C_7=2048/1275$ at $c_*=20/9$.

With the Appendix~B normalization used in Table~\ref{tab:bounds},
$C_{45}-\HB(45)>0.000020$ and $\HB(46)-C_{46}>0.000096$.
At order 46 the Gaussian bound improves the earlier Davie--Reeds
bound by more than $0.08588$. Even using only Theorem~4.1
of \cite{KGHJM2026}, the Gaussian bound exceeds $C_{46}$ by more
than $0.000095$.
The derivative estimate in Section~\ref{sec:cross} shows that both
normalizations give a stronger bound than $C_d$ at every larger finite order.
We obtain the finite-order bounds by evaluating the game of
\cite{KGHJM2026} with vectors of prescribed dimension.
As $d\to\infty$, the cubic bound tends to $9\pi/16$, while the
Gaussian bound recovers the earlier benchmark
$\HB(\infty)=D_\infty=1/0.564015352833$ from
\cite[Appendix~B]{KGHJM2026}. Thus the gain over the earlier
benchmark is exactly zero in the unrestricted limit.

The threshold characterizes the optimality of aligned hemispheres.
Section~\ref{sec:beyond} shows that for each fixed $d\ge3$ a small
increase in $c$ yields a strictly larger ratio than $C_d$.
Determining the maximizing responses beyond the transition would
quantify this gain. The order-four analysis of \cite{KGMarseille2026}
provides one such example. Another question is how few settings
suffice for a finite Bell functional to approach $C_d$.
The cell construction in \eqref{kgapp:finite} proves existence without
giving practical matrix sizes.

\section*{Use of AI tools}
The authors conceived the project and formulated the conjecture proved in Theorem~\ref{thm:main}. ChatGPT 6.3 Astra developed the proof, drafted the manuscript, and revised it in response to the authors’ feedback. Claude reviewed an earlier draft. Symbolic algebra and exact rational arithmetic were used to check the identities and inequalities. The paper includes all comparisons needed for the proof.

\section*{Acknowledgements}
We thank S\'ebastien Designolle and Sebastian Pokutta for useful discussions.

We acknowledge support from the European Union through the CHIST-ERA MoDIC project and from the National Research, Development and Innovation Office of Hungary (NKFIH) under Grant Nos.~2023-1.2.1-ERA\_NET-2023-00009 and~K145927.

\clearpage
\appendix
\section{The Gaussian comparisons}\label{app:rect}
We give the finite comparisons used in Proposition~\ref{prop:profiles}.
For each rectangle in the $(y,\xi)$ plane, we bound $\mathcal F(Y,T)$
by integrating at a single pair $(Y,T)$. Equation~\eqref{eq:rect}
then gives the required bound throughout the rectangle. All numbers
needed for the integrations are given below as rationals.
\subsection{How to read the tables}
Tables A, B and C use the constants in \eqref{tab:parameters}.
Divide the first eight columns by $1000$ and the last column by $10000$.
Each line gives $[l,u]\times[m,v]$ for $(y,\xi)$, the test pair $(Y,T)$,
two lists of integration endpoints, and an upper bound $U$ on
$\mathcal F(Y,T)$. Each squared distance in \eqref{eq:rect} is largest at an
endpoint of its coordinate interval. Thus it suffices to check
\begin{equation}\label{eq:boxcheck}
 U-AY^2-BT^2-\zeta Y+A\max\{(l-Y)^2,(u-Y)^2\}
  +B\max\{(m-T)^2,(v-T)^2\}<h_0.
\end{equation}
The three values of $h_0$ are $1191/312500$, $947/225000$ and
$6923/625000$, respectively. The smallest margins in \eqref{eq:boxcheck}
occur in rows 9, 8 and 4 of Tables A, B and C, respectively, and
exceed $.00009$, $.00014$ and $.00010$. Consecutive intervals in the
first two columns cover $[0,2.64]$. Within each such interval,
the next two columns cover the full range of $\xi$.

\paragraph{Integration endpoints.}
Set $a=Y-\theta T$, $b=T$, and $p=P-1/2$ or $P+1/2$ for the columns
$J_-$ or $J_+$, respectively. Split the integrand in $F_p$ into
the positive parts of the two polynomials
\[
 q_s(t)=s(a+bt^2)-pt-Ht^3,\qquad s=\pm1.
\]
The intervals below are truncated at $5$. The sign on a listed endpoint
specifies $s$, and its magnitude gives the coordinate. The first
entry is the end of an interval starting at zero. A second entry,
if present, gives the start of another interval going to $5$,
except that a pair in parentheses gives both endpoints of that
interval. For example $447,-2133$ means $[0,.447]$ with $s=1$
and $[2.133,5]$ with $s=-1$. An entry $5000$ denotes
the full interval $[0,5]$. All other endpoints are rounded to the
nearest $.001$.

Here is a rational test that excludes any unlisted interval. For each
$q=q_s$ take consecutive $L,R$ in
\[
 0,\quad .7,\quad 1.2,\quad 2.3,\quad 4.4,\quad 5 .
\]
Substitution from the tables gives $q(L)q(R)\ne0$ and at most one
sign change, ignoring zeros, in
\[
 q(L),\quad 3q(L)+(R-L)q'(L),\quad
 3q(R)-(R-L)q'(R),\quad q(R).
\]
These are the coefficients in ascending order of
$(1+w)^3 q((L+Rw)/(1+w))$. Descartes' rule of signs therefore gives
at most one root in $(L,R)$, and there is one precisely when the
endpoint signs differ. Each such interval contains one listed root
for that sign $s$. Substitution at the listed magnitude plus and minus
$.0005$ gives opposite signs. This accounts for 52, 53 and 44 interior
roots in Tables A, B and C, respectively. The sign of $q_s(0)$
determines which intervals to integrate.

\paragraph{Error allowance.}
Here $|a|\le4$, $|b|\le1.6$, $p\le2.245$ and $0\le H\le.138$.
The discarded tail is at most
\[
 \int_5^\infty (4+1.6t^2)g(t)\,dt
 \le (4/5+1.6\cdot5.2)g(5)<.000035 .
\]
For the last inequality, use
$e^{25/2}>\sum_{j=0}^{24}(25/2)^j/j!$.
At each root the polynomial vanishes and $|q'_s|<30$ on $[0,5]$.
Even allowing six displaced endpoints per integral costs at most
$6\cdot15(.0005)^2=.0000225$. There are at most two active
intervals per column. Including the rational primitive bound below,
the total error in the average of the two columns is bounded by
\[
 .000035+.0000225+2(2.4\cdot10^{-6})<.000063 .
\]
In each row, let $\overline F$ be the average evaluated by the rational
formula below. The smallest values of $U-\overline F$ occur in rows
5, 14 and 14 of A, B and C, respectively. Each exceeds $.00011$.
Thus $\mathcal F(Y,T)\le\overline F+.000063<U$ on every row.

\subsection{Rational evaluation of the primitives}
For a short arithmetic check put $g(t)=\exp(-t^2/2)$ and define
$R(t)=N(t)/V(t)$ by the following coefficient lists, in ascending order.
\[
\begin{array}{c|rr@{\qquad}c|rr}
 j&N_j&V_j&j&N_j&V_j\\\hline
 0&125331414&100000000&5&1841606&11032370\\
 1&164738822&211231018&6&190052&1850875\\
 2&105780920&202938931&7&9269&190052\\
 3&41786307&116243132&8&0&9269\\
 4&10842317&43609375&&&
\end{array}
\]
For $t\ge0$, $0\le R(t)\le1.254$ by coefficient comparison.
Also
\[
 |R'(t)-tR(t)+1|\le2\cdot10^{-7}.
\]
Indeed, in each degree $j=0,\dots,16$ one checks
\[
 5\,000\,000\left|
 \sum_{i+k=j+1}(i-k)N_iV_k
 -\sum_{i+k=j-1}N_iV_k+\sum_{i+k=j}V_iV_k
 \right|\le\sum_{i+k=j}V_iV_k .
\]
This is a coefficientwise bound after multiplying by $V^2$.
Thus $-Rg$ is a primitive of $g$ up to a derivative error bounded by
$2\cdot10^{-7}g$.

For $0\le t\le5$ let $z=t^2/128$, $h(z)=120-60z+12z^2-z^3$, and set
\[
 G_0(t)=\left(\frac{h(z)}{h(-z)}\right)^{64}.
\]
The power requires just six successive squarings. The identity
\[
 \frac{d}{dz}\left[\log\frac{h(z)}{h(-z)}+z\right]
 =\frac{-z^6}{h(z)h(-z)}
\]
and $h(z)h(-z)=14400-720z^2+24z^4-z^6\ge14000$ on $[0,25/128]$ give
$0\le1-G_0/g\le64(25/128)^7/(7\cdot14000)<10^{-8}$.

For each listed interval with sign $s$, evaluate the rational
expression
\[
 \big[p-sbt+H(t^2+2)-s(a+b)R(t)\big]G_0(t)
\]
at the upper endpoint and subtract its value at the lower endpoint.
Indeed, replacing $G_0$ by $g$ and differentiating gives
$q_s g+s(a+b)(tR-R'-1)g$.
For $|a|\le5$, $|b|\le2$, $|p|\le3$ and $0\le H\le1/5$,
the total primitive error per interval is below $2.4\cdot10^{-6}$.
Indeed the derivative error from $R$ integrates to at most
$7\cdot 2\cdot10^{-7}\sqrt{\pi/2}$ and the replacement of $g$ by
$G_0$ costs at most $28\cdot10^{-8}$ at each endpoint.

\clearpage
\paragraph{An alternative using only polynomials.}
One may check the same integral bounds independently of $R$ and $G_0$.
Replace $g(t)$ by $\sum_{j=0}^{48}(-t^2/2)^j/j!$ on the listed
intervals. Taylor's theorem bounds the uniform error on $[0,5]$ by
$(25/2)^{49}/49!<10^{-9}$. Write $q_s(t)=\sum_{i=0}^3 q_i t^i$.
The resulting integral on $[L,R]$ is
\[
 \sum_{i=0}^3\sum_{j=0}^{48}
 \frac{q_i(-1)^j(R^{i+2j+1}-L^{i+2j+1})}{2^j j!\,(i+2j+1)} .
\]
Since $|q_s|<73$ and the intervals in each column are disjoint, the
error in either column is at most $365\cdot10^{-9}$. Adding this
amount and the tail and endpoint allowances $.000035+.0000225$ to
the average of the two polynomial integrals leaves a margin greater
than $.00005$ below $U$ in every row.

\paragraph{Worked example with the rational primitives.}
The first line of A gives $Y=.2$, $T=-.65$, $a=.369$,
$p=1.245$ or $2.245$. The two positive intervals start at zero and end
at $.259$ and $.157$ to the precision specified. For instance,
$.369-1.245t-.65t^2-.138t^3$ changes sign between $.2585$ and $.2595$.
The opposite sign has no positive interval since
$.65t-.138t^2\le .65^2/(4\cdot.138)<1.245$.
The two rational differences lie in $(.0496064,.0496065)$
and $(.0293440,.0293441)$. Their mean is below $.039476$, giving
$U=.0396$ after the error allowance. The left side of
\eqref{eq:boxcheck} is $.00313979904$, below $.0038112$.

\subsection*{Table A}
\noindent The parameters are those of row A in \eqref{tab:parameters}.
Multiply $U$ by $10^{-4}$ and all other entries by $10^{-3}$.
\begin{center}
\small\setlength{\tabcolsep}{4.2pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}rrrrrrrrr@{}}
\toprule
$l$&$u$&$m$&$v$&$Y$&$T$&$J_-$&$J_+$&$U$\\
\midrule
0 & 400 & -1250 & -36 & 200 & -650 & 259 & 157 & 396\\
0 & 400 & -36 & 1250 & 300 & 725 & 95 & 50 & 41\\
400 & 920 & -1250 & -84 & 650 & -675 & 508 & 332 & 1813\\
400 & 920 & -84 & 1250 & 650 & 775 & 504,(2258,2853) & 215 & 723\\
920 & 1280 & -1250 & -80 & 1100 & -675 & 711 & 489 & 4007\\
920 & 1280 & -80 & 130 & 1100 & 25 & 829 & 483 & 3510\\
920 & 1280 & 130 & 1250 & 650 & 1100 & 497,795 & 177,(3350,4443) & 1742\\
1280 & 1480 & -1250 & -55 & 1425 & -675 & 839 & 594 & 5991\\
1280 & 1480 & -55 & 57 & 1375 & 0 & 995 & 599 & 5332\\
1280 & 1480 & 57 & 1250 & 825 & 775 & 3293 & 309 & 1622\\
1480 & 1720 & -1250 & -21 & 1775 & -650 & 970 & 702 & 8430\\
1480 & 1720 & -21 & 12 & 1600 & -25 & 1113 & 690 & 7012\\
1480 & 1720 & 12 & 43 & 1600 & 25 & 1141 & 695 & 7016\\
1480 & 1720 & 43 & 457 & 1600 & 250 & 1327 & 718 & 7102\\
1480 & 1720 & 457 & 1250 & 875 & 1550 & 5000 & 254,1409 & 6225\\
1720 & 2080 & -1250 & 58 & 2275 & -600 & 1149 & 851 & 12419\\
1720 & 2080 & 58 & 200 & 1900 & 125 & 1395 & 835 & 9606\\
1720 & 2080 & 200 & 611 & 1900 & 400 & 1840 & 899 & 10075\\
1720 & 2080 & 611 & 1250 & 1150 & 1525 & 5000 & 494,1179 & 8570\\
2080 & 2640 & -1250 & 277 & 3300 & -500 & 1492 & 1144 & 22120\\
2080 & 2640 & 277 & 535 & 2375 & 400 & 2199 & 1154 & 14988\\
2080 & 2640 & 535 & 640 & 2350 & 575 & 2942 & 1266 & 15533\\
2080 & 2640 & 640 & 814 & 2350 & 725 & 3975 & 1460 & 16384\\
2080 & 2640 & 814 & 1043 & 2350 & 925 & 5000 & 2934 & 17827\\
2080 & 2640 & 1043 & 1250 & 2350 & 1600 & 5000 & 5000 & 24084\\

\bottomrule
\end{tabular*}\end{center}
\clearpage
\subsection*{Table B}
\noindent The parameters are those of row B in \eqref{tab:parameters}.
Multiply $U$ by $10^{-4}$ and all other entries by $10^{-3}$.
\begin{center}
\small\setlength{\tabcolsep}{4.2pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}rrrrrrrrr@{}}
\toprule
$l$&$u$&$m$&$v$&$Y$&$T$&$J_-$&$J_+$&$U$\\
\midrule
0 & 680 & -1200 & -169 & 325 & -700 & 447,-2133 & 281,-3395 & 1437\\
0 & 680 & -169 & 125 & 350 & -25 & 305 & 166 & 426\\
0 & 680 & 125 & 1200 & 450 & 1025 & -43,1194 & -24,2151 & 1739\\
680 & 1280 & -1200 & -231 & 975 & -725 & 766,-2394 & 520,-3527 & 4553\\
680 & 1280 & -231 & 84 & 975 & -75 & 815 & 457 & 3129\\
680 & 1280 & 84 & 1200 & 825 & 1000 & 476,704 & 166,2014 & 2870\\
1280 & 1600 & -1200 & -207 & 1450 & -725 & 962,-2589 & 676,-3683 & 7679\\
1280 & 1600 & -207 & 57 & 1425 & -75 & 1154 & 656 & 6217\\
1280 & 1600 & 57 & 1200 & 1075 & 700 & 5000 & 383,2731 & 3760\\
1600 & 1920 & -1200 & -165 & 1850 & -700 & 1118,-2803 & 800,-3915 & 10714\\
1600 & 1920 & -165 & -70 & 1750 & -125 & 1344 & 795 & 8977\\
1600 & 1920 & -70 & 326 & 1750 & 125 & 1759 & 813 & 8799\\
1600 & 1920 & 326 & 1200 & 1325 & 1225 & 5000 & 442,1337 & 8128\\
1920 & 2240 & -1200 & -54 & 2550 & -650 & 1381,-3196 & 1011,-4365 & 16863\\
1920 & 2240 & -54 & 172 & 2075 & 50 & 1889 & 962 & 11951\\
1920 & 2240 & 172 & 303 & 2075 & 225 & 5000 & 1006 & 12221\\
1920 & 2240 & 303 & 1200 & 1800 & 750 & 5000 & 1004,1903 & 10717\\
2240 & 2640 & -1200 & 164 & 3525 & -525 & 1786,-4034 & 1317 & 26859\\
2240 & 2640 & 164 & 313 & 2450 & 225 & 5000 & 1229 & 16297\\
2240 & 2640 & 313 & 442 & 2450 & 375 & 5000 & 1356,4458 & 16739\\
2240 & 2640 & 442 & 715 & 2425 & 575 & 5000 & 5000 & 17270\\
2240 & 2640 & 715 & 1200 & 2425 & 1600 & 5000 & 5000 & 23821\\

\bottomrule
\end{tabular*}\end{center}
\subsection*{Table C}
\noindent The parameters are those of row C in \eqref{tab:parameters}.
Multiply $U$ by $10^{-4}$ and all other entries by $10^{-3}$.
\begin{center}
\small\setlength{\tabcolsep}{4.2pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}rrrrrrrrr@{}}
\toprule
$l$&$u$&$m$&$v$&$Y$&$T$&$J_-$&$J_+$&$U$\\
\midrule
0 & 960 & -1200 & -318 & 475 & -775 & 663,-1889 & 426,-2942 & 3176\\
0 & 960 & -318 & 78 & 475 & -125 & 545 & 280 & 1144\\
0 & 960 & 78 & 1200 & 625 & 975 & 1,973 & 1,1999 & 2297\\
960 & 1600 & -1200 & -332 & 1275 & -775 & 1018,-2244 & 709,-3225 & 8142\\
960 & 1600 & -332 & -63 & 1275 & -200 & 1182 & 673 & 6275\\
960 & 1600 & -63 & 1200 & 1175 & 625 & 5000 & 467,2653 & 4890\\
1600 & 1840 & -1200 & -268 & 1750 & -750 & 1204,-2470 & 859,-3459 & 11859\\
1600 & 1840 & -268 & 22 & 1700 & -125 & 1555 & 865 & 9773\\
1600 & 1840 & 22 & 1200 & 1425 & 725 & 5000 & 650,2040 & 7313\\
1840 & 2200 & -1200 & -213 & 2250 & -725 & 1388,-2698 & 1011,-3701 & 16309\\
1840 & 2200 & -213 & -78 & 2025 & -150 & 1749 & 1009 & 12976\\
1840 & 2200 & -78 & 134 & 2025 & 25 & 2248 & 1044 & 12837\\
1840 & 2200 & 134 & 1200 & 1625 & 775 & 5000 & 903,1613 & 9470\\
2200 & 2640 & -1200 & -26 & 3250 & -625 & 1773,-3293 & 1316,-4436 & 26376\\
2200 & 2640 & -26 & 153 & 2425 & 50 & 2989 & 1268 & 17210\\
2200 & 2640 & 153 & 548 & 2425 & 350 & 5000 & 1573,3999 & 17654\\
2200 & 2640 & 548 & 1200 & 2400 & 1600 & 5000 & 5000 & 22800\\

\bottomrule
\end{tabular*}\end{center}


\clearpage
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3.3pt plus 0.6pt}
\bibitem{Grot}
A. Grothendieck, R\'esum\'e de la th\'eorie m\'etrique des produits
tensoriels topologiques, Bol. Soc. Mat. S\~ao Paulo \textbf{8}, 1--79 (1953).

\bibitem{Pisier}
G. Pisier, Grothendieck's theorem, past and present,
Bull. Amer. Math. Soc. \textbf{49}, 237--323 (2012). \arxiv{1101.4195}.

\bibitem{WikiGI}
Wikipedia contributors, \href{https://en.wikipedia.org/wiki/Grothendieck_inequality}
{Grothendieck inequality}, \emph{Wikipedia}, accessed \literaturedate.
See the definition and the historical tables in the section on the
Grothendieck constant of order $d$.

\bibitem{Alon}
N. Alon and A. Naor, Approximating the cut-norm via Grothendieck's inequality,
SIAM J. Comput. \textbf{35}, 787--803 (2006).

\bibitem{Bell}
J. S. Bell, On the Einstein Podolsky Rosen paradox,
Physics Physique Fizika \textbf{1}, 195--200 (1964).

\bibitem{CHSH}
J. F. Clauser, M. A. Horne, A. Shimony and R. A. Holt,
Proposed experiment to test local hidden-variable theories,
Phys. Rev. Lett. \textbf{23}, 880--884 (1969).

\bibitem{Brunner}
N. Brunner, D. Cavalcanti, S. Pironio, V. Scarani and S. Wehner,
Bell nonlocality, Rev. Mod. Phys. \textbf{86}, 419--478 (2014).
\arxiv{1303.2849}.

\bibitem{Ts80}
B. S. Cirel'son, Quantum generalizations of Bell's inequality,
Lett. Math. Phys. \textbf{4}, 93--100 (1980).

\bibitem{Ts87}
B. S. Tsirelson, Quantum analogues of the Bell inequalities:
The case of two spatially separated domains,
J. Soviet Math. \textbf{36}, 557--570 (1987).

\bibitem{Werner}
R. F. Werner, Quantum states with Einstein--Podolsky--Rosen correlations
admitting a hidden-variable model, Phys. Rev. A \textbf{40}, 4277--4281 (1989).

\bibitem{AGT}
A. Ac\'in, N. Gisin and B. Toner, Grothendieck's constant and local
models for noisy entangled quantum states, Phys. Rev. A \textbf{73},
062105 (2006). \arxiv{quant-ph/0606138}.

\bibitem{Hirsch}
F. Hirsch, M. T. Quintino, T. V\'ertesi, M. Navascu\'es and N. Brunner,
Better local hidden variable models for two-qubit Werner states and an
upper bound on the Grothendieck constant $K_{\mathrm G}(3)$,
Quantum \textbf{1}, 3 (2017). \arxiv{1609.06114}.

\bibitem{Designolle}
S. Designolle, G. Iommazzo, M. Besan\c con, S. Knebel, P. Gel\ss{}
and S. Pokutta, Improved local models and new Bell inequalities via
Frank--Wolfe algorithms, Phys. Rev. Research \textbf{5}, 043059 (2023).
\arxiv{2302.04721}.

\bibitem{BV}
E. Bene and T. V\'ertesi, Heuristic lower bounds on real Grothendieck
constants of finite and infinite order (2026). \arxiv{2609.35399v1}.

\bibitem{KGMarseille2026}
Marseille Team Maths, The real Grothendieck constant of order four
exceeds $3/2$ (2026). \hexagon{2612.01243v1}.

\bibitem{KGHJM2026}
S. Heilman, C. Jones and G. Malavolta,
Primal/dual method for the Grothendieck constant (2026).
\arxiv{2610.10477v2}.

\bibitem{Krivine}
J.-L. Krivine, Constantes de Grothendieck et fonctions de type positif
sur les sph\`eres, Adv. Math. \textbf{31}, 16--30 (1979).

\bibitem{FR}
P. C. Fishburn and J. A. Reeds, Bell inequalities, Grothendieck's
constant, and root two, SIAM J. Discrete Math. \textbf{7}, 48--56 (1994).

\bibitem{Vertesi}
T. V\'ertesi, More efficient Bell inequalities for Werner states,
Phys. Rev. A \textbf{78}, 032112 (2008). \arxiv{0806.0096}.

\bibitem{DBV}
P. Divi\'anszky, E. Bene and T. V\'ertesi, Qutrit witness from the
Grothendieck constant of order four, Phys. Rev. A \textbf{96}, 012113
(2017). \arxiv{1707.04719}.

\bibitem{DVP}
S. Designolle, T. V\'ertesi and S. Pokutta, Better bounds on finite-order
Grothendieck constants with applications to Bell nonlocality,
Phys. Rev. A \textbf{113}, 022401 (2026). \arxiv{2409.03739}.

\bibitem{GPU}
I. M\'arton, E. Bene, P. Divi\'anszky and G. Dr\'otos, Classical
bounds on two-outcome bipartite Bell expressions and linear
prepare-and-measure witnesses: Efficient computation in parallel
environments such as graphics processing units, Comput. Phys. Commun.
\textbf{316}, 109809 (2025). \arxiv{2503.21596}.

\bibitem{MBDV}
I. M\'arton, E. Bene, P. Divi\'anszky and T. V\'ertesi, Exact classical
bounds of bipartite correlation Bell inequalities using improved
branch-and-bound (2026). \arxiv{2611.22893}.

\bibitem{Singh}
G. Singh, Hemisphere rigidity for odd spherical transforms and the
Grothendieck constant of order three (2026). \hexagon{2612.01714v3}.

\bibitem{Pokutta}
S. Pokutta, \href{https://lemmata.iol.berlin/grothendieck-lower-bounds/}
{Bounds for finite-order Grothendieck constants}, Lemmata, 2611.00009,
revision of 14 December 2026.

\bibitem{Davie}
A. M. Davie, A lower bound for $K_{\mathrm G}$, unpublished manuscript (1984).

\bibitem{Reeds}
J. A. Reeds, A new lower bound on the real Grothendieck constant,
unpublished manuscript (1991).

\bibitem{Heilman}
S. Heilman, A lower bound for Grothendieck's constant (2026).
\arxiv{2603.22616}.

\bibitem{JM}
C. Jones and G. Malavolta, The Grothendieck constant is strictly larger
than Davie--Reeds' bound (2026). \arxiv{2603.30039}.

\bibitem{Saha}
R. Saha, A. Li, A. Xue, S. Chaudhuri, A. Klivans, P. K. Kothari and
R. Meka, New lower and upper bounds for the Grothendieck constant
(2026). \arxiv{2608.11158}.

\bibitem{BMMN}
M. Braverman, K. Makarychev, Y. Makarychev and A. Naor,
The Grothendieck constant is strictly smaller than Krivine's bound,
Forum Math. Pi \textbf{1}, e4 (2013). \arxiv{1103.6161}.

\bibitem{HeilmanUpper}
S. Heilman, An upper bound on Grothendieck's constant (2026).
\arxiv{2606.00247}.

\bibitem{BOV}
J. Bri\"et, F. M. de Oliveira Filho and F. Vallentin,
Grothendieck inequalities for semidefinite programs with rank constraint,
Theory Comput. \textbf{10}, 77--105 (2014). \arxiv{1011.1754}.

\bibitem{Folland}
G. B. Folland, How to integrate a polynomial over a sphere,
Amer. Math. Monthly \textbf{108}, 446--448 (2001).

\bibitem{DaiXu}
F. Dai and Y. Xu, \emph{Approximation Theory and Harmonic Analysis on
Spheres and Balls}, Springer Monographs in Mathematics, Springer,
New York (2013).
\end{thebibliography}
\end{document}